\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[width=154mm,height=243mm,centering]{geometry}
\usepackage{booktabs}
\IfFileExists{needspace.sty}{\usepackage{needspace}}{%
  \newcommand{\Needspace}[1]{\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi}%
}
\IfFileExists{microtype.sty}{\usepackage[expansion=false]{microtype}}{}
\ifdefined\pdfgentounicode
  \IfFileExists{glyphtounicode.tex}{%
    \input{glyphtounicode.tex}%
    \pdfgentounicode=1\relax
  }{}
\fi
\usepackage[hidelinks,pdfauthor={Bo He},pdftitle={Nonexistence of D(+/-1)-quintuples in imaginary quadratic integer rings}]{hyperref}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{introtheorem}[theorem]{Theorem}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Nonexistence of $D(\pm1)$-quintuples in\\ imaginary quadratic integer rings}
\author{Bo He\\[0.65em]
\small 1. Mathematisches Institut, Georg-August-Universit\"at G\"ottingen,\\[-0.1em]
\small Bunsenstra\ss e 3--5, 37073 G\"ottingen, Germany\\[-0.1em]
\small E-mail: \href{mailto:bo.he@mathematik.uni-goettingen.de}{\nolinkurl{bo.he@mathematik.uni-goettingen.de}}\\[0.5em]
\small 2. Institute of Applied Mathematics, Aba Teachers University,\\[-0.1em]
\small Wenchuan, Sichuan 623002, China\\[-0.1em]
\small E-mail: \href{mailto:bhe@live.cn}{\nolinkurl{bhe@live.cn}}}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $K$ be an imaginary quadratic field and $\mathcal O_K$ its ring of
integers. We give an argument for the uniform bound $m\le4$ for sets of
distinct nonzero elements $a_1,\ldots,a_m\in\mathcal O_K$ satisfying
$a_i a_j+\varepsilon\in\mathcal O_K^2$ for $1\le i<j\le m$, where
$\varepsilon\in\{1,-1\}$. The first step is to show that the four smallest
entries $a,b,c,d$ (in absolute value) of a hypothetical
$D(\varepsilon)$-quintuple form a regular quadruple, that is,
\[
 (a+b-c-d)^2=4\varepsilon(ab+\varepsilon)(cd+\varepsilon).
\]
The argument combines gap principles, simultaneous Hermite--Pad\'e
approximation, congruences arising from Pell equations and finite
computations in exact integer arithmetic. For $\varepsilon=1$, compatible
Pell reductions then lead to the classical nonexistence theorems for
positive integer $D(1)$-quintuples and $D(-1)$-quadruples. For
$\varepsilon=-1$, a regular quadruple is impossible unless $K=\Q(\sqrt{-1})$,
in which case multiplication by $\sqrt{-1}$ reduces the problem to the positive
sign.
\end{abstract}
\begin{quote}
\end{quote}

\section{Introduction}

Let $R$ be an integral domain and let $n\in R$. A set of $m$ distinct
nonzero elements $\{a_1,\ldots,a_m\}\subset R$ is called a $D(n)$-$m$-tuple
in $R$ if, for each $1\le i<j\le m$, there exists $x_{ij}\in R$ such that
\[
 a_i a_j+n=x_{ij}^2.
\]
As usual, a $D(1)$-tuple is called a Diophantine tuple. In the classical
integer problem, the entries $a_i$ are required to be positive.

Diophantus found the rational Diophantine quadruple
$\{1/16,33/16,17/4,105/16\}$. Fermat found the integer quadruple
$\{1,3,8,120\}$, which Euler extended to a rational quintuple by adjoining
$777480/8288641$. In 1969, Baker and Davenport~\cite{BakerDavenport}
proved that Fermat's quadruple cannot be extended by a fifth positive
integer. In 2004, Dujella~\cite{DujellaFinite} proved the nonexistence of
integer Diophantine sextuples and the finiteness of integer Diophantine
quintuples. A further step was taken by Fujita~\cite{Fujita}, who showed
that the four smallest members of a hypothetical integer quintuple
necessarily form a regular quadruple (see below). The quintuple conjecture
was settled by He, Togb\'e and Ziegler~\cite{HTZ} in 2019.

\begin{introtheorem}\label{thm:classical-plus}
There is no $D(1)$-quintuple in positive integers.
\end{introtheorem}

The analogous problem for $D(-1)$-tuples has a different critical
cardinality. There are triples, such as $\{1,2,5\}$, but no quadruple
was known. Dujella, Filipin and Fuchs~\cite{DFF} established effective
finiteness in 2007. Following the quantitative results of Bonciocat,
Cipu and Mignotte~\cite{BCM2012}, the same authors~\cite{BCM} proved
the following theorem in 2022.

\begin{introtheorem}\label{thm:classical-minus}
There is no $D(-1)$-quadruple in positive integers.
\end{introtheorem}

We consider $D(\varepsilon)$-tuples for $\varepsilon\in\{1,-1\}$ in the
full ring of integers $\OK$ of $K=\Q(\sqrt{-\kappa})$, where $\kappa$ is a
positive squarefree integer. Thus we do not restrict ourselves to
$\Z[\sqrt{-\kappa}]$. Zero is permitted as a square.

Dujella~\cite{DujellaGaussian} related the existence of $D(z)$-quadruples
in $\Z[\sqrt{-1}]$ to the representation of $z$ as a difference of two squares
in 1997. Abu Muriefah and Al-Rashed~\cite{AbuMuriefah} and
Franu\v{s}i\'c and Soldo~\cite{FS} studied the corresponding questions
in $\Z[\sqrt{-2}]$ and the Eisenstein integers, respectively.

To formulate the extension problem, let $\{a,b,c\}$ be a
$D(\varepsilon)$-triple in $\OK$ and write
\[
 ab+\varepsilon=r^2,\qquad ac+\varepsilon=s^2,\qquad
 bc+\varepsilon=t^2.
\]
The two formal regular extension values are
\begin{equation}\label{eq:regular}
 d_{\pm}=a+b+c+2\varepsilon(abc\pm rst).
\end{equation}
They satisfy $ad_{\pm}+\varepsilon=\varepsilon(at\pm rs)^2$ and the
analogous identities for $b$ and $c$. If $\varepsilon$ is a square in
$K$, each $d_{\pm}$ that is nonzero and distinct from $a,b,c$ extends
the triple. In general, a $D(\varepsilon)$-quadruple $\{a,b,c,d\}$ is
called regular if $d=d_+$ or $d=d_-$, or equivalently if
\begin{equation}\label{eq:symmetric}
 (a+b-c-d)^2=4\varepsilon(ab+\varepsilon)(cd+\varepsilon).
\end{equation}
The difference of the two sides is symmetric in the four entries.
A quadruple which is not regular is called irregular.

Several regularity results are known for one-parameter families.
In 2008, Franu\v{s}i\'c~\cite{FranusicTriple} showed that the only
extension of $\{k-1,k+1,4k\}$ to a quadruple in $\Z[\sqrt{-1}]$, for
$k\in\Z[\sqrt{-1}]\setminus\{0,\pm1\}$, is obtained by adjoining
$16k^3-4k$. Bayad, Filipin and Togb\'e~\cite{BFT} proved in 2016
that the only extension of $\{k,4k+4,9k+6\}$ in $\Z[\sqrt{-1}]$, for
$k\ne0,-1$, is obtained by adjoining $144k^3+240k^2+124k+20$.
Ad\v{z}aga, Filipin and Franu\v{s}i\'c~\cite{AFF} considered the
family $\{k-1,k+1,16k^3-4k\}$, using linear forms in logarithms to
obtain partial results. The pair $\{1,3\}$ was also investigated by
Franu\v{s}i\'c~\cite{FranusicPair} and Franu\v{s}i\'c and Kreso~\cite{FK},
who excluded its extension to a quintuple in the orders
$\Z[\sqrt{-\kappa}]$.

The study of Pell equations over imaginary quadratic fields goes back
to Fjellstedt~\cite{Fjellstedt}. Jadrijevi\'c and Ziegler~\cite{JadrjevicZiegler}
obtained effective estimates for systems of such equations by
simultaneous approximation.

The first uniform bounds, independent of $K$, were due to
Ad\v{z}aga~\cite{Adzaga} (2018 preprint) for $D(1)$ and to
Gupta~\cite{Gupta} for $D(-1)$. Cipu and Fujita~\cite{CF24,CF22}
improved both bounds. In October 2026, Franu\v{s}i\'c and Pejkovi\'c~\cite{FP}
announced the bound $5$ for $D(1)$. Table~\ref{tab:bounds} summarizes
this progress.

\begin{table}[htbp]
 \centering
 \begin{tabular}{@{}lccc@{}}
 \toprule
 Authors & Year & $D(1)$ & $D(-1)$\\
 \midrule
 Ad\v{z}aga~\cite{Adzaga} & 2021 & $42$ & --\\
 Gupta~\cite{Gupta} & 2021 & -- & $36$\\
 Cipu and Fujita~\cite{CF24} & 2024 & $24$ & $24$\\
 Cipu and Fujita~\cite{CF22} & 2026 & $22$ & $22$\\
 Franu\v{s}i\'c and Pejkovi\'c~\cite{FP} & 2026 & $5$ & --\\
 \bottomrule
 \end{tabular}
 \vspace{4pt}
 \caption{Uniform upper bounds for the cardinality of $D(\pm1)$-tuples in $\OK$.}
 \label{tab:bounds}
\end{table}

\Needspace{6\baselineskip}
Fermat's quadruple belongs to every $\OK$. For the positive sign, the
remaining question is therefore the existence of a quintuple; see
\cite[Problem~1.11]{Dujella}. Our main theorem is as follows.

\begin{introtheorem}\label{thm:main}
Let $K$ be an imaginary quadratic field and let $\OK$ be its ring of
integers. For each $\varepsilon\in\{1,-1\}$, every
$D(\varepsilon)$-tuple in $\OK$ has at most four elements.
\end{introtheorem}

The two signs are treated separately in Theorems~\ref{thm:plus}
and~\ref{thm:minus}. Section~\ref{sec:negative} develops only the
additional lemmas required for the negative sign. The finite ranges for
both signs are treated by exact computation. The bound is attained for
$D(1)$ in every field and for $D(-1)$ in $\Z[\sqrt{-1}]$.

The regularity of arbitrary integral quadruples is a separate question.
In particular, the irregular polynomial quadruple of Dujella and
Jura\v{s}i\'c~\cite{DJ} over $\Q(\sqrt{-3})[X]$ does not give a
counterexample over $\OK$: its constant entry $\sqrt{-3}/2$ has norm
$3/4$ and is not an algebraic integer. We shall require regularity only
for the first four members of a hypothetical quintuple.

For the positive sign, the main feature of our approach is to reduce
the nonexistence problem over $\OK$ to the two classical integer
problems stated at the beginning of this section. After the regularity of the first
four members of a hypothetical quintuple has been established,
a common Pell reduction leads to an initial parameter $f\in\OK$.

If $f=0$, compatibility of the Pell representations on all six pairs
of the regular quadruple is used to force all five entries to be
rational integers of the same sign. Simultaneous negation, if needed,
yields a $D(1)$-quintuple in positive integers, contrary to
Theorem~\ref{thm:classical-plus}.

The remaining case occurs only when $K=\Q(\sqrt{-1})$. After normalization,
$f=a=\sqrt{-1}$, and the Gaussian valuation argument is used to show that four
of the five entries are of the form $x_j\sqrt{-1}$, $j=1,2,3,4$, where the
$x_j$ are positive integers. Since $(x_j\sqrt{-1})(x_k\sqrt{-1})+1=-(x_jx_k-1)$, these
integers would form a $D(-1)$-quadruple, contrary to
Theorem~\ref{thm:classical-minus}.
Thus the two integer nonexistence theorems are the final arithmetic
inputs for the positive-sign argument. For the negative sign, the
absence of regular quadruples outside the Gaussian field allows
us to conclude without repeating this last reduction.

\section{Outline of the argument}\label{sec:outline}

Suppose that $\{a,b,c,d,e\}$ is a Diophantine quintuple in $\OK$.
Relabel the entries so that
\begin{equation}\label{eq:order}
 A=|a|\le B=|b|\le C=|c|\le D=|d|\le E=|e|.
\end{equation}
Equal moduli are allowed. The argument for Theorem~\ref{thm:plus}
consists of two independent parts.

The first part establishes regularity of the first four entries.
Suppose that $\{a,b,c,d\}$ is irregular. The gap principles in
Sections~\ref{sec:preliminaries} and~\ref{sec:gap}, together with the finite
range treated in Proposition~\ref{prop:finite}, give the separation
needed for simultaneous approximation. More precisely, the estimates
used in Section~\ref{sec:large} are
\[
 \begin{gathered}
 D\ge6\cdot10^{13},\qquad B\le (D/60)^{1/6},\\
 C\le\frac{D^{1/3}}{2A^{2/3}},\qquad 9D^3<E<D^{43}.
 \end{gathered}
\]
The upper bound for $E$ is obtained in Section~\ref{sec:upper} by
Hermite--Pad\'e approximation over $\OK$. It limits the relevant Pell
indices to at most $22$. With these indices bounded, a congruence modulo
$d$ becomes an equality in $\OK$. The equality excludes an irregular
first quadruple, giving Theorem~\ref{thm:first}.

The second part starts with a regular quadruple and is independent of
the first. In Section~\ref{sec:common}, a common reduction of three Pell
equations produces a parameter $f\in\OK$ and roots satisfying
\[
 r_p^2=1+pf,\qquad X_p^2=1+pe,\qquad
 X_p\equiv r_p\pmod{2p}\quad(p\in\{a,b,c,d\}).
\]
Either $f=0$, or, after a change of signs and
labelling, $K=\Q(\sqrt{-1})$ and $f=a=\sqrt{-1}$. The reduction is then transferred to
all six pairs of the quadruple in Section~\ref{sec:edges}. In the
zero case, congruences at primes above $2$ and comparison with conjugate
recurrences reduce the problem to Theorem~\ref{thm:classical-plus}.
In the Gaussian case, the corresponding valuation argument leads to
Theorem~\ref{thm:classical-minus}. These cases are considered in
Sections~\ref{sec:local} and~\ref{sec:gauss}, respectively.

Combining the two parts gives the proof of Theorem~\ref{thm:plus}
in Section~\ref{sec:positive}. The finite enumerations for $D(1)$ are
described in Section~\ref{sec:finite}. The adaptations for $D(-1)$
and the corresponding finite enumeration are collected in
Section~\ref{sec:negative}, which concludes with
Theorem~\ref{thm:minus}. Together these give Theorem~\ref{thm:main}.

\Needspace{8\baselineskip}
\section{Preliminaries and a first gap}\label{sec:preliminaries}

The full ring of integers of $K=\Q(\sqrt{-\kappa})$ is
\begin{equation}\label{eq:ring}
 \OK=
 \begin{cases}
 \Z\bigl[(1+\sqrt{-\kappa})/2\bigr], &\kappa\equiv3\pmod4,\\
 \Z[\sqrt{-\kappa}],&\kappa\equiv1,2\pmod4.
 \end{cases}
\end{equation}
We use the usual complex absolute value, so that
$|z|^2=\operatorname{N}_{K/\Q}(z)$ for $z\in\OK$.
We write $A=|a|,\ldots,E=|e|$ for the moduli of tuple entries.
For a general pair $(p,q)$ we use $r_{pq}^2=1+pq$,
choosing its sign when needed.  The matrix $M_{pq}$ follows the
coordinate order $(p,q)$.  Square roots of the original fifth-entry
equations are written $X_p^2=1+pe$; reduced
roots are distinguished by a hat.  Temporary symbols are defined
locally when they are used.

Until Section~\ref{sec:negative}, we work with $D(1)$-tuples. For a fixed
triple $\{a,b,c\}$ we keep the notation $r,s,t$ of Section~1 with
$\varepsilon=1$, choosing their signs as needed. Throughout these
sections, the regular extension formula \eqref{eq:regular} and the
regularity relation \eqref{eq:symmetric} are used with $\varepsilon=1$.

\begin{lemma}\label{lem:integral-basis}
Every $z\in\OK$ is uniquely expressible as
\[
 z=\frac{u+v\sqrt{-\kappa}}2,\qquad
 \begin{cases}
  u\equiv v\pmod2,&\kappa\equiv3\pmod4,\\
  u\equiv v\equiv0\pmod2,&\kappa\equiv1,2\pmod4.
 \end{cases}
\]
Moreover,
\[
 \operatorname{N}_{K/\Q}(z)=|z|^2=\frac{u^2+\kappa v^2}{4}\in\Z_{\ge0}.
\]
For $z\ne0$ we have $|z|\ge1$.  If $z$ is nonreal, then
$\operatorname{N}_{K/\Q}(z)\ge \kappa/4$; in fact $\operatorname{N}_{K/\Q}(z)\ge \kappa$ when
$\kappa\not\equiv3\pmod4$.
\end{lemma}
\begin{proof}
The expression and parity conditions follow from the integral basis
in \eqref{eq:ring}.  The norm identity is immediate.  Since a nonzero
algebraic integer has positive integral norm in an imaginary quadratic
field, $|z|\ge1$.  For a nonreal element $v\ne0$; if $\kappa\not\equiv3\pmod4$
then $v$ is a nonzero even integer.  These observations give the two
lower bounds.
\end{proof}

\begin{lemma}[Unit-square obstruction]\label{lem:unit-square}
Let $u\in\OK^\times$.  If $1+u=v^2$ with $v\in\OK$, then
$u=-1$ and $v=0$.  If $1+u^2=v^2$ with $v\in\OK$, then
$u^2=-1$ and $v=0$.
\end{lemma}
\begin{proof}
In the first case $(v-1)(v+1)=u$, so both factors are units.
Every unit in an imaginary quadratic integer ring has complex modulus
one.  The parallelogram identity gives
\[
 2=|v-1|^2+|v+1|^2=2|v|^2+2,
\]
whence $v=0$ and $u=-1$.  In the second case
$(v-u)(v+u)=1$, so $|v-u|=|v+u|=1$.
As $|u|=1$, the same identity gives $v=0$ and $u^2=-1$.
\end{proof}

\begin{lemma}[Rational integer squares]\label{lem:rational-square}
If $n\in\Z_{>0}$ is a square in $\OK$, it is a square in $\Z$.
If $n\in\Z_{<0}$ is a square in $\OK$, then $n=-\kappa k^2$ for
some $k\in\Z$, where $K=\Q(\sqrt{-\kappa})$.
\end{lemma}
\begin{proof}
Write a square root as $z=x+y\sqrt{-\kappa}$ with $x,y\in\Q$.
Since $z^2$ is rational, $xy=0$.  For a positive square $y=0$,
and hence $z\in\Q\cap\OK=\Z$.  For a negative square $x=0$.
A purely imaginary algebraic integer in $K$ has the form
$k\sqrt{-\kappa}$ with $k\in\Z$, as follows from the integral basis
in \eqref{eq:ring}.  The assertion follows.
\end{proof}

\subsection{Pell reduction}

For distinct entries $p,q$, choose $r_{pq}\in\OK$ with $r_{pq}^2=1+pq$.
The ordered pair $(p,q)$ determines the order of the two Pell
coordinates. Define $P_n,Q_n$ by
\[
 (r_{pq}+\sqrt{r_{pq}^2-1})^n=P_n(r_{pq})+\sqrt{r_{pq}^2-1}\,Q_n(r_{pq})
 \qquad(n\in\Z),
\]
as a polynomial identity, so $P_{-n}=P_n$ and $Q_{-n}=-Q_n$.
For any solution $Z^2=1+pg$, $X^2=1+qg$ the matrix
\begin{equation}\label{eq:matrix}
 M_{pq}=\begin{pmatrix}r_{pq}&p\\ q&r_{pq}\end{pmatrix},
 \qquad
 M_{pq}^n=\begin{pmatrix}P_n(r_{pq})&pQ_n(r_{pq})\\qQ_n(r_{pq})&P_n(r_{pq})\end{pmatrix}
\end{equation}
preserves $qZ^2-pX^2=q-p$. The new value of $g$ after one step is
$(1+2pq)g+p+q+2r_{pq}ZX$. Thus it is integral, also for the inverse
step. Moreover $M_{pq}^2$ preserves the first coordinate modulo $2p$
and the second modulo $2q$.

\begin{lemma}\label{lem:reduce}
Suppose $r_{pq}\ne0$. Write $P=|p|$, $Q=|q|$ and $J=|1-p/q|$.
Choose $\xi=r_{pq}+\sqrt{pq}$ with $\rho=|\xi|>1$. By taking an integral
power of $M_{pq}$ one may arrange that
\[
 |Z|^2\le\frac{J}{4}(\rho+\rho^{-1}+2).
\]
If one requires an even power, one may instead arrange that
\[
 |Z|^2\le\frac{J}{2}\bigl(|1+pq|+PQ+1\bigr).
\]
\end{lemma}
\begin{proof}
If both eigenvalues had modulus one, their half-sum $r_{pq}$ would be a
rational integer in $[-1,1]$. This is excluded by $r_{pq}\ne0$ and $pq\ne0$.
The two quantities $Z\pm pX/\sqrt{pq}$ have product $1-p/q\ne0$
and are multiplied by $\xi^{\pm1}$ under $M_{pq}$. Make the first modulus
lie between $\sqrt J\,\rho^{-1/2}$ and $\sqrt J\,\rho^{1/2}$, or
between $\sqrt J/\rho$ and $\sqrt J\,\rho$ for even steps.
Bound their half-sum using their fixed product in absolute value and
$\rho^2+\rho^{-2}=2(|1+pq|+PQ)$.
\end{proof}

\subsection{The first gap}

\begin{lemma}\label{lem:pair}
Among the three quadruples in a quintuple containing a fixed pair,
at least one is irregular.
\end{lemma}
\begin{proof}
Suppose that all three quadruples
$\{a,b,d,e\}$, $\{a,c,d,e\}$, and $\{b,c,d,e\}$ are regular.
Subtracting the regularity equations for $\{a,b,d,e\}$ and
$\{a,c,d,e\}$, and dividing by $b-c$, gives the first identity
below.  The equations for $\{a,b,d,e\}$ and $\{b,c,d,e\}$ similarly
give the second:
\[
 2a+b+c-2d-2e=4a(1+de),\qquad
 a+2b+c-2d-2e=4b(1+de).
\]
Subtracting these identities yields $(3+4de)(a-b)=0$.  Since
$a\ne b$ and $|de|\ge1$, the reverse triangle inequality gives
$|3+4de|\ge1$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:weak}
If $\{a,b,c,d\}$ is irregular and $C\ge25$, then
\[
 D>(3.01)^2 A^2C^3,\qquad |\sqrt{1+cd}|>3AC^2.
\]
\end{lemma}
\begin{proof}
Suppose $1\le h=\sqrt{D/C}\le3.01AC$.  We first choose a
permutation $i,j,k$ of $a,b,c$ such that
$K_0=|k|\ge0.87C$ and
$|i-j|\le1.87\sqrt{K_0C}$.
If $A\le0.87C$, take $i=a$, $j=b$, and $k=c$.  Then $K_0=C$ and
\[
 |i-j|\le A+B\le1.87C=1.87\sqrt{K_0C}.
\]
Suppose instead that $A>0.87C$.  All three moduli then exceed
$0.87C$.  Among the three arguments of $a,b,c$, two have circular
angular separation $\theta\le2\pi/3$, since the three successive
angular gaps sum to $2\pi$.  Relabel these two entries as $i,j$, and
let $k$ be the remaining entry.  We have $K_0=|k|>0.87C$ and
$\cos\theta\ge-1/2$, so
\[
 \begin{aligned}
 |i-j|^2
 &=|i|^2+|j|^2-2|i||j|\cos\theta\\
 &\le |i|^2+|j|^2+|i||j|\le3C^2.
 \end{aligned}
\]
Finally, $\sqrt3<1.87\sqrt{0.87}$, and hence
$|i-j|\le\sqrt3C<1.87\sqrt{K_0C}$, as required.

Fix a square root of $kd$ and take $z=\sqrt{kd}\sqrt{1+1/(kd)}$.
For $x=i,j$ set
\[
 \varepsilon_x=x\sqrt{kd}\sqrt{(1+1/(xk))(1+1/(xd))}-xz.
\]
The square roots near $1$ are taken with positive real part.
The first term squares to $(1+xk)(1+xd)$, so $\varepsilon_x\in\OK$.
The exact remainder is
\[
 \sqrt{(1+u)(1+v)}-1-\frac{u+v}{2}
 =-\frac{(u-v)^2}{4(\sqrt{(1+u)(1+v)}+1+(u+v)/2)}.
\]
Here $|u|,|v|\le t_0=1/(0.87\cdot25)$, and the real part of the
parenthesis in the denominator is at least
$\sqrt{1-2t_0-t_0^2}+1-t_0>2/1.05$.
The linear terms after multiplication by $x$ cancel in the difference.
Using $|1/(kd)|\le1/(0.87\cdot25^2)$ for the remaining constant term gives
\[
 |\varepsilon_i-\varepsilon_j|
 \le \frac{0.935\cdot1.001}{h}
 +\frac{1.05(h+2h^{-1}+h^{-3})}{4(0.87)^{3/2}AC}.
\]
This is a convex function of $h$. At the two endpoints it is less
than $0.988$ and $0.987$, respectively, since $AC\ge25$.
Hence $\varepsilon_i=\varepsilon_j=\varepsilon$. Squaring gives
$2z\varepsilon=k+d-x+(1-\varepsilon^2)/x$ for $x=i,j$.
Subtracting the two identities gives $\varepsilon^2=ij+1$ and then
$2z\varepsilon=k+d-i-j$, contrary to irregularity. Finally
$|1+cd|\ge CD-1>9A^2C^4$.
\end{proof}

\section{The largest entry and finite ranges}\label{sec:finite}

The first aim is to show that a regular quadruple contained in a
quintuple cannot contain its largest entry. We then treat small pairs
and obtain a finite-range regularity result. For the finite searches
we use the following elementary square test.

By Lemma~\ref{lem:integral-basis}, for
$z=(x+y\sqrt{-\kappa})/2$, the integers $x,y$ have the same parity
if $\kappa\equiv3\pmod4$, and are both even otherwise. A square root
$(u+v\sqrt{-\kappa})/2$ must satisfy
\[
 k^2=(x^2+\kappa y^2)/4,\qquad u^2=2k+x,\qquad uv=y,
 \qquad k\ge0.
\]
We take $u\ge0$. If $u=0$ we require $y=0$ and $\kappa v^2=-2x$.
Finally one checks the parity and squares the candidate root.
Integer square roots are obtained from an initial approximation by exact
integer corrections. The regularity identity \eqref{eq:symmetric} is
checked by exact comparison of the two coordinates.

\begin{proposition}\label{prop:top}
Let $\{a,b,c,d,e\}$ be a Diophantine quintuple in $\OK$ satisfying
\eqref{eq:order}. No quadruple containing $e$ is regular.
Moreover, a Diophantine quadruple in $\OK$ whose entries all have
modulus less than $6$ must be $\{1,-1,3,-3\}$, with
$K=\Q(\sqrt{-2})$.
\end{proposition}
\begin{proof}
Fix an entry $e$ of maximal modulus. By Lemma~\ref{lem:pair}, some
quadruple containing $d,e$ is irregular. For $D\ge25$,
Lemma~\ref{lem:weak} yields $E>9D^3$. A regular quadruple containing
$e$ would give, by \eqref{eq:regular},
\[
 E\le3D+2D^3+2(D^2+1)^{3/2}<4.02D^3 .
\]

For $D<25$ enumerate the vertices $0<\operatorname{N}_{K/\Q}(x)\le624$, joining distinct
$x,y$ when $1+xy$ is a square. Each edge root has norm at most $625$.
If $\kappa>2500$, Lemma~\ref{lem:integral-basis} shows that all four
vertices and all six roots must be rational integers. Such a quadruple would already appear with real
vertices and real roots in the list for $\kappa=1$. The list below contains
none of this kind.

For each squarefree $\kappa\le2500$, put the vertices in a fixed total
order. For an edge $i<j$ intersect the lists of
later neighbours of $i$ and $j$. Each adjacent pair $k<l$ in this
intersection gives exactly one quadruple. For each of its four triples,
form both values of \eqref{eq:regular}. Discard repetitions of vertices
and values of modulus less than $D$. Test the remaining values against
the omitted vertex, counting with multiplicity. The nonempty lists are
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$\kappa$ & Quadruples & Tests & Extensions\\
\midrule
1&10&30&0\\
2&4&10&0\\
3&17&48&0\\
7&3&8&0\\
14&1&2&0\\
23&1&2&0\\
\midrule
Total&36&100&0\\
\bottomrule
\end{tabular}
\end{center}
There are $1523$ fields, $254222$ edges and $45438$ triangles.
For the assertion with $D<6$, use vertex norm at most $35$ and root
norm at most $36$. Only squarefree
$\kappa\le144$ are needed, by Lemma~\ref{lem:integral-basis}.
There are $89$ such radicands and the sole quadruple is
$\{1,-1,3,-3\}$ for $\kappa=2$.
\end{proof}

\subsection{Pairs with zero root}

By Lemma~\ref{lem:unit-square}, if two members of a Diophantine
tuple are units, then their product equals $-1$.  Thus there can be
at most two units in a tuple.  Up to simultaneous negation and
complex conjugation, the distinct unit pairs are $\{1,-1\}$ and
$\{\omega,-\omega^2\}$, where
$\omega=(-1+\sqrt{-3})/2$.  The latter occurs only in the
Eisenstein ring.

\begin{lemma}\label{lem:units}
A nonzero common extension $g$ of $\{1,-1\}$ has one of the forms
\begin{align*}
 g&=\pm(\kappa n^2+1) &&(m^2-\kappa n^2=2),\\
 g&=\pm2mn\sqrt{-\kappa} &&(m^2-\kappa n^2=1)
\end{align*}
with $m,n$ positive integers. A nonzero common extension of
$\{\omega,-\omega^2\}$ has the form
$g=(1\pm hk)\sqrt{-3}/2$ with $h,k>0$ and $h^2-3k^2=-2$.
\end{lemma}
\begin{proof}
For the first pair take $U^2=1+g$, $V^2=1-g$, so $U^2+V^2=2$.
Write the real and imaginary coefficient vectors of $(2U,2V)$
in the basis $1,\sqrt{-\kappa}$ as $(hr,hs)$ and $(-ks,kr)$.
This is possible since the two integral vectors are orthogonal,
and we take $\gcd(r,s)=1$. The real vector is nonzero. We obtain
$(r^2+s^2)(h^2-\kappa k^2)=8$. The only possible primitive sums of two
squares dividing $8$ are $1,2$.
For $r^2+s^2=1$, integrality gives even $h,k$.
For $r^2+s^2=2$, odd $h,k$ would require $\kappa\equiv3\pmod4$, inconsistent
with $h^2-\kappa k^2=4$ modulo $4$. Substitution of $|h|=2m$, $|k|=2n$
now gives the two formulas. A zero value of $k$ gives no nonzero $g$.

For the other pair multiply the two squares by $\omega^2,\omega$,
respectively. This gives $U^2=\omega^2+g$ and $V^2=\omega-g$.
The same argument gives $(r^2+s^2)(h^2-3k^2)=-4$.
The value $r^2+s^2=1$ is impossible modulo $3$, so $r^2+s^2=2$.
Expanding $U^2$ gives the last formula, with signs absorbed into
the choice of $\pm$.
\end{proof}

\begin{lemma}[Eisenstein unit obstruction]\label{lem:eisenstein}
Let $K=\Q(\sqrt{-3})$ and $\omega=(-1+\sqrt{-3})/2$.
A Diophantine tuple in $\OK$ containing
$\{\omega,-\omega^2\}$ has at most four members.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:units}, every nonzero common extension of
$\{\omega,-\omega^2\}$ has the form
$g=n\sqrt{-3}$ with $n\in\Z\setminus\{0\}$.
If there were three such distinct extensions, two of their
coefficients, say $n_1,n_2$, would have the same sign.  Then
\[
 1+(n_1\sqrt{-3})(n_2\sqrt{-3})=1-3n_1n_2<0
\]
is an integer congruent to $1$ modulo $3$.  By
Lemma~\ref{lem:rational-square}, a negative rational integer
which is a square in $\OK$ must be divisible by $3$.
This contradiction proves the assertion.  An alternative
proof follows from \cite[Lemma~7.10]{FP}.
\end{proof}

\begin{lemma}\label{lem:nounits}
If $\{a,b,c,d\}$ is regular in an ordered quintuple, the quintuple
contains at most one unit and no pair with product $-1$. Also $D\ge6$.
\end{lemma}
\begin{proof}
Two units must be the first two entries.  In the Eisenstein case
Lemma~\ref{lem:eisenstein} excludes any quintuple containing the
corresponding exceptional pair.  This avoids a separate unit-Pell
analysis in that field.

In the remaining case regularity gives $d=-c$ by \eqref{eq:symmetric}.
Each of $c,e,ce$ is a common extension of $\{1,-1\}$, in the sense that
both $1+g$ and $1-g$ are squares. For $\kappa=1$ neither equation in
Lemma~\ref{lem:units} has a solution with $m,n>0$. For $\kappa>1$ let
$\epsilon>1$ be the least positive unit greater than one of norm one
in $\Z[\sqrt{\kappa}]$ having positive conjugate, and put $\theta=\log\epsilon$.
The positive norm-one units with positive conjugate are generated by
$\epsilon$, by division by a suitable power of the least one.
Here existence already follows from the putative extension.
Indeed for $m^2-\kappa n^2=2$ use $(m+n\sqrt{\kappa})^2/2$, and for
$m^2-\kappa n^2=1$ use $(m+n\sqrt{\kappa})^2$.
Thus every modulus in question is either $\cosh(j\theta)$ or
$\sinh(j\theta)$ for some integer $j\ge1$.

We have $\epsilon\ge2+\sqrt3$. For $x=\epsilon^{-1}\le2-\sqrt3$,
\[
 2x(1+x^2)<(1-x^2)^2,\qquad
 (1+x^2)^2<2(1-x^2).
\]
If $m,n$ are the indices of $|c|,|e|$, these inequalities give
\[
 \cosh((m+n-1)\theta)<|ce|<\sinh((m+n)\theta),
\]
which leaves no possible index for $|ce|$. This excludes two units.
The assertion $D\ge6$ follows from Proposition~\ref{prop:top}.
\end{proof}

\subsection{The finite range for irregular quadruples}

\begin{proposition}\label{prop:finite}
Let $\{a,b,c,d\}$ be a Diophantine quadruple in $\OK$ with
$A\le B\le C\le D$. If
\[
 B<100,\qquad C<18821,\qquad D<6\cdot10^{13},
\]
then the quadruple is regular.
\end{proposition}
\begin{proof}
Put $C_0=18821$, $D_0=6\cdot10^{13}$. We first consider the pairs
with $r^2=1+ab\ne0$. All of $a,b,r$ have norm at most $10000$.
For each squarefree $\kappa\le40000$, take $r$ in the closed first
quadrant, using conjugation and its sign. Take one of $\pm a$ by
simultaneous negation, and set $b=(r^2-1)/a$. Keep the integral
solutions with $a\ne b$ and $0<\operatorname{N}_{K/\Q}(a)\le \operatorname{N}_{K/\Q}(b)\le9999$.
In particular the norm of $a$ divides $\operatorname{N}_{K/\Q}(r^2-1)$.

For each pair, Lemma~\ref{lem:reduce} with $p=a$ and second entry $b$
gives a reduced solution
\[
 x^2=1+ag_0,\qquad y^2=1+bg_0,\qquad
 |x|^2\le 1+\sqrt{AB+1}<102.
\]
Here $|1-a/b|\le2$ and $\rho+\rho^{-1}\le2\sqrt{AB+1}$.
Enumerate $\operatorname{N}_{K/\Q}(x)\le102$ up to sign, test the integrality of
$g_0=(x^2-1)/a$ and test $1+bg_0$ for a square. Starting from each
solution, run both directions of the recurrence
\begin{align*}
 g_1&=(1+2ab)g_0+a+b\pm2rxy,\\
 g_{j+2}&=(2+4ab)g_{j+1}-g_j+2(a+b).
\end{align*}
These identities follow by applying \eqref{eq:matrix} in the two
directions at a given solution and adding the two resulting values.
They cover all solutions by the reduction just proved.
Since $|g_0|\le103$ and $|2+4ab|=|4r^2-2|>5$, we stop at the first
$|g_j|\ge D_0$. Indeed the next modulus is then strictly larger, and
the same holds at every later step. The multiplier bound follows
from $\operatorname{N}_{K/\Q}(r)\ge2$ or a direct check of units other than $\pm1$.

For $\kappa>40000$ all of $a,b,r$ must be rational integers. More generally
for $\kappa>408$ and $a,b,r$ rational we may omit the pair. To see this,
take $a,b$ positive, which is possible since $r^2=1+ab\ne0$.
Then $b\ge2$. The reduced $x$ is real by the norm bound, hence
$y^2=1+(b/a)(x^2-1)$ is nonnegative unless $x=0$.
In that case $a=1$ and $|y|^2\le99$, so $y$ must again be real.
Consequently every generated solution has rational integral coordinates
and $1+bg_j\ge0$, whence $g_j\ge0$. The last square test for two
distinct nonzero extensions is a positive integer square test.
The field $\kappa=1$ already covers this case.

For $r=0$ use Lemma~\ref{lem:units}. In the ordinary case
$|g|\ge \kappa n^2$, so only fields admitting an extension with $\kappa n^2<C_0$
need be retained. For these fields run through $\kappa n^2<D_0$.
In the Eisenstein case $2|g|\ge3k^2-2-\sqrt3$, so
$3k^2<2D_0+10$ suffices.

In each list retain $B\le |g|<D_0$, remove $a,b$ and duplicates,
and test all unordered pairs $c,d$ with $C\le D$ and $C<C_0$.
For every retained extension both original square conditions are checked.
Whenever $1+cd$ is a square, we test \eqref{eq:symmetric}.
The counts, with multiplicity across different initial pairs, are
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Initial pair & Pairs & Extensions & Tests & Regular\\
\midrule
$r\ne0$ & $1\,881\,939$ & $7\,614\,414$ & $6\,800\,595$ & $2\,077\,127$\\
$\{1,-1\}$ & $213$ & $1\,530$ & $3\,052$ & $232$\\
$\{\omega,-\omega^2\}$ & $1$ & $25$ & $147$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
There are $24310$ squarefree radicands in the first loop.
None of the $6803794$ comparisons gives an irregular quadruple.
\end{proof}

\section{A stronger gap principle}\label{sec:gap}

\begin{proposition}\label{prop:gap}
Let $\{a,b,c,d\}$ be an irregular Diophantine quadruple with
$A\le B\le C\le D$. If $B\ge100$, then
\[
 D\ge60 B^3 C^3.
\]
\end{proposition}

Throughout this section we suppose, to the contrary, that
$B\ge100$ and $D<60B^3C^3$. Write
\[
 z^2=cd+1,\qquad Z=|z|,\qquad X=Z/C^2.
\]
The proof of Lemma~\ref{lem:weak} excludes
$\sqrt{D/C}\le 3.01AC$. Thus
\begin{equation}\label{gap:range}
 3A\le X<7.75B^{3/2}.
\end{equation}
We shall compare two and four backward steps in two Pell equations.
Three backward steps in the first equation will determine the only
initial values that survive this comparison.

\subsection{Backward steps}

For $p\in\{a,b\}$ put $P=|p|$, and choose $r_{pc},y_p\in\OK$ with
$r_{pc}^2=pc+1$ and $y_p^2=pd+1$. Choose $\nu_{pc}\in\mathbb C$ with $\nu_{pc}^2=pc$.
Choose the signs of $r_{pc}$ and $y_p$ so that $r_{pc}/\nu_{pc}$ and $cy_p/(\nu_{pc}z)$
have positive real part. Define
\[
 M_{cp}=\begin{pmatrix}r_{pc}&c\\p&r_{pc}\end{pmatrix},\qquad
 \binom{w_j(p)}{v_j(p)}=M_{cp}^{-j}\binom{z}{y_p}.
\]
In computations with one pair we suppress $p$. There is an element
$g_j\in\OK$ such that
\begin{equation}\label{gap:gj}
 w_j^2=1+cg_j,\qquad v_j^2=1+pg_j.
\end{equation}
Indeed, $g_0=d$ and direct multiplication gives
\[
 g_{j+1}=p+c+(1+2pc)g_j-2r_{pc} w_jv_j.
\]
The first row of $M_{cp}^{-2}$ is $(1+2pc,-2cr_{pc})$, so
\begin{equation}\label{gap:even}
 w_{2j}(p)\equiv z\pmod{2c}.
\end{equation}

Set $\xi=r_{pc}+\nu_{pc}$, $L=z+cy_p/\nu_{pc}$ and
\[
 V_j=w_j+cv_j/\nu_{pc}=L\xi^{-j},\qquad
 V'_j=w_j-cv_j/\nu_{pc}.
\]
Since $V_jV'_j=1-c/p$, we have
\begin{equation}\label{gap:V}
 w_j=\frac12\left(V_j+\frac{1-c/p}{V_j}\right),\qquad
 V_j=\frac{2z\lambda_j}{(2\nu_{pc})^j},\qquad
 \lambda_j=\frac{L}{2z}\left(\frac{2\nu_{pc}}{\xi}\right)^j .
\end{equation}
For $0\le j\le4$ we shall use the uniform bounds
\begin{equation}\label{gap:lambda}
 |\lambda_j-1|<0.011,\qquad |\lambda_j^{-1}-1|<0.011.
\end{equation}
To check these, the two ratios whose signs were fixed above have
squares $1+1/(pc)$ and $1+(c/p-1)/z^2$, respectively. For $|u|<1$
the square root with positive real part satisfies
\[
 |\sqrt{1+u}-1|\le\frac{|u|}{1+\sqrt{1-|u|}}.
\]
Indeed, $r_{pc}/\nu_{pc}=\sqrt{1+1/(pc)}$ and
$cy_p/(\nu_{pc}z)=\sqrt{1+(c/p-1)/z^2}$ with the branches chosen above.
Since $P\le C$, $X\ge3A$, and $|z|=XC^2$, we have
\[
 \left|\frac1{pc}\right|\le\frac1{PC}\le\frac1{100},
 \qquad
 \left|\frac{c/p-1}{z^2}\right|
 \le\frac{2}{9PC^3}.
\]
Applying the square-root inequality gives
\[
 \left|\frac{\xi}{2\nu_{pc}}-1\right|<\frac{0.251}{PC},
 \qquad
 \left|\frac{L}{2z}-1\right|<\frac{0.056}{PC^3}
 <\frac{0.112}{PC^3}.
\]
For example, the first bound in \eqref{gap:lambda} follows by
majorizing the binomial series by
$(1+0.112/10^6)(1-0.251/100)^{-4}-1$.
For the reciprocal the corresponding majorant is
$(1+0.251/100)^4/(1-0.112/10^6)-1$.

If $g_j\ne0$, one of the two terms $V_j,V'_j$ is large. More precisely,
\begin{equation}\label{gap:long}
 \max\{|V_j|,|V'_j|\}
 \ge \sqrt C\left(\sqrt{1-1/C}+\sqrt{1-1/P}\right).
\end{equation}
In fact, divide $w_j$ and $cv_j/\nu_{pc}$ by the same square root of $cg_j$.
Their squares become $1+1/(cg_j)$ and $1+1/(pg_j)$. The absolute
values of their real parts are at least $\sqrt{1-1/C}$ and
$\sqrt{1-1/P}$, since $|g_j|\ge1$. One of the sum and the difference
has real part of absolute value at least the sum of these bounds.
This proves \eqref{gap:long}.

\subsection{Comparison of the even steps}

For brevity put $H=X/\sqrt B$. Substitution in \eqref{gap:V} gives
\begin{align}
 w_2(b)&=\frac{z\lambda_2(b)}{4bc}
             +\frac{(b-c)c}{z\lambda_2(b)},\label{gap:w2}\\
 w_4(a)&=\frac{z\lambda_4(a)}{16a^2c^2}
             +\frac{4a(a-c)c^2}{z\lambda_4(a)}.\label{gap:w4}
\end{align}
In particular,
\begin{align}
 \frac{|w_2(b)|}{C}
 &\le1.011\left(\frac{X}{4B}+\frac{2}{XC}\right),\label{gap:b2}\\
 \frac{|w_4(a)|}{C}
 &\le1.011\left(\frac{X}{16A^2 C}+
                  \frac{4A(1+A/C)}{X}\right).\label{gap:a4}
\end{align}

\begin{lemma}\label{gap:compare}
If $H\le4.2$, then $A=1$, $H>3.5$ and $w_2(b)=w_4(a)=w$, where
\[
 0.85\,\frac C{\sqrt B}<|w|<
 1.07\,\frac C{\sqrt B}.
\]
\end{lemma}

\begin{proof}
By \eqref{gap:range}, $A/B\le 1.4/\sqrt B\le0.14$. Hence
\eqref{gap:b2} and \eqref{gap:a4} give
\[
 |w_2(b)|<0.114 C,\qquad |w_4(a)|<1.57 C.
\]
Their difference is divisible by $2c$ by \eqref{gap:even}, so it is zero.
Comparing the second term of \eqref{gap:w4} with the other three terms
of \eqref{gap:w2} and \eqref{gap:w4}, and multiplying by $X/C$, gives
\begin{equation}\label{gap:compareineq}
 3.956 A(1-A/C)
 \le1.011\left\{\frac{H^2}{4}
        \left(1+\frac{B}{4A^2 C}\right)+\frac{2}{C}\right\}.
\end{equation}
If $A\ge\sqrt2$, the function $A(1-A/C)$ is increasing on
$\sqrt2\le A\le0.14C$, since its derivative is at least
$1-0.28>0$. Also $C\ge B\ge100$, and hence
\[
3.956A(1-A/C)\ge
3.956\sqrt2\left(1-\frac{\sqrt2}{100}\right)>5.515.
\]
The right side of \eqref{gap:compareineq} is less than $5.04$,
a contradiction. Since $A^2$ is a positive integer, $A<\sqrt2$
forces $A=1$.
Taking $A=1$ in \eqref{gap:compareineq} yields $H>3.5$.
Finally \eqref{gap:w2} gives
\[
 0.989\,\frac H4-\frac{2.022}{HC}
 \le\frac{\sqrt B}{C}|w|
 \le1.011\left(\frac H4+\frac2{HC}\right).
\]
The asserted inequalities follow.
\end{proof}

\begin{lemma}\label{gap:zero}
We have $g_3(b)=0$.
\end{lemma}

\begin{proof}
Suppose $g_3(b)\ne0$. By \eqref{gap:V} and \eqref{gap:range},
\[
 |V_3(b)|=\frac{|\lambda_3(b)|X\sqrt C}{4B^{3/2}}
           <1.959\sqrt C.
\]
Equation \eqref{gap:long} now gives $|V'_3(b)|\ge2\sqrt{0.99 C}$.
Since $V_3(b)V'_3(b)=1-c/b$, we obtain
\[
 |1-b/c|=\frac BC |V_3(b)V'_3(b)|
 \ge\frac{0.989\sqrt{0.99}}{2} H>0.492H.
\]
Thus $H<2/0.492<4.2$ and $B/C>0.492H-1$.
Lemma~\ref{gap:compare} applies. The common value $w$ determines
$g=g_2(b)=g_4(a)=(w^2-1)/c$. In particular $g\ne0$ because $|w|>1$.
From the upper bound for $\sqrt B\,|w|/C$ in that proof we deduce
\[
 |g|\le\frac{1.011^2(H/4+0.006)^2}{0.492H-1}+0.01<1.12.
\]
The last function of $H$ is convex on $[3.5,4.2]$, and both endpoint
values are less than $1.12$. Hence $|g|=1$.

Since $A=|g|=1$, both $a$ and $g$ are units and hence so
is $ag$.  By \eqref{gap:gj}, the element $v_4(a)$ satisfies
$v_4(a)^2=1+ag$.  Lemma~\ref{lem:unit-square} therefore gives
\[
 ag=-1,\qquad v_4(a)=0.
\]
This argument applies uniformly to the Gaussian and Eisenstein
unit groups, without any classification by $|1+ag|$.
Applying $M_{ca}^4$ to $(w,0)^{\mathsf T}$ gives
\[
 Z=|w|\,|1+8ac+8a^2c^2|>6C^{5/2},
\]
contrary to $X\le4.2\sqrt B$.
\end{proof}

\subsection{The third step with zero parameter}

Choose $r,s,t\in\OK$ with $r^2=1+ab$, $s^2=1+ac$ and
$t^2=1+bc$. Choose their signs independently as required.
By Lemma~\ref{gap:zero}, both coordinates after three backward steps
for $b$ are signs. Applying $M_{cb}^3$ and choosing the signs of $z,t$ gives
\begin{equation}\label{gap:third}
 z=t(1+4bc)+c(3+4bc),\qquad X\le8.1B .
\end{equation}
A change of sign of $z$ is accompanied by a change of sign of $y_a$
and $y_b$. The bound for $X$ follows from $|t|\le\sqrt{BC+1}$.

We shall use the smaller in modulus, denoted by $e_0$, of the two
regular extensions of $a,b,c$ in \eqref{eq:regular}. Their product is
$a^2+b^2+c^2-2ab-2ac-2bc-4$, and the larger modulus is at least
$2ABC-A-B-C$. Consequently
\begin{equation}\label{gap:small}
 |e_0|\le\frac{(A+B+C)^2+4}{2ABC-A-B-C}
       \le C\,\frac{9+4/C^2}{2AB-3}<0.046C .
\end{equation}

\begin{lemma}\label{gap:short}
We have $|w_4(a)|<0.62 C$.
\end{lemma}

\begin{proof}
If $H\le4.2$, this follows from Lemma~\ref{gap:compare}.
Assume $H>4.2$, so that $X>42$.

If $g_3(a)=0$, the same calculation as in \eqref{gap:third} gives
$z\equiv\pm s+c\pmod{2c}$. Thus $2c$ divides one of $s\pm t$.
Neither is zero, since $a\ne b$. It follows that
$|s|\ge2C-\sqrt{C^2+1}>C-1/(2C)$, whence $A>C-3/C$.
The first bound in \eqref{gap:small} now gives $|e_0|<1$:
indeed $A>C-3/C$, $B\ge100$ and $C\ge100$ imply
\[
 |e_0|<\frac{9C^2+4}{2B(C^2-3)-3C}<0.046<1.
\]
Since $e_0\in\OK$, it follows that $e_0=0$.
The product formula then gives $(c-a-b)^2=4(ab+1)$.
For a suitable choice of $r$ we have $c=a+b+2r$, and
$s^2=(a+r)^2$, $t^2=(b+r)^2$. Therefore one of $s\pm t$ has
modulus $C$, and the square of the other modulus is at most
$2|s|^2+2|t|^2-C^2\le3C^2+4$. Neither can be divisible by $2c$.

We may thus assume $g_3(a)\ne0$. If $A\ge2$, the larger of
$|V_3(a)|,|V'_3(a)|$ exceeds $1.70\sqrt C$ by \eqref{gap:long}.
The smaller is at most
\[
 \frac{(1+A/C)\sqrt C}{1.70 A}<0.43\sqrt{C/A},
\]
because $(1+A/C)/\sqrt A$ decreases for $2\le A\le C$.
On the other hand,
\[
 |V_3(a)|\ge\frac{0.989 X\sqrt C}{4A^{3/2}}
          \ge\frac{3\cdot0.989}{4}\sqrt{C/A}.
\]
It follows that $|V_3(a)|>1.70\sqrt C$ and $X>6A^{3/2}$.
Combining \eqref{gap:a4} and \eqref{gap:third} gives
\[
 \frac{|w_4(a)|}{C}
 \le1.011\left(\frac{8.1}{64}
            +\frac{2(1+A/C)}{3\sqrt A}\right)<0.62.
\]
If $1\le A<2$, the right side of \eqref{gap:a4} is at most
$1.011(X/(16C)+8.16/X)$. This convex function is less than
$0.53$ at both ends of $[42,8.1C]$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
Write $w=w_4(a)$. By \eqref{gap:even} and \eqref{gap:third},
\[
 w=t+\sigma c,\qquad \sigma\equiv1\pmod2 .
\]
Lemma~\ref{gap:short} gives $|\sigma|<0.62+\sqrt{1+C^{-2}}<\sqrt3$.
Its norm is odd, so $\sigma$ is a unit. Since $2\mid \sigma-1$, we have
$\sigma=\pm1$.

Choose the signs of $r,s$ so that $e_0=a+b+c+2abc-2rst$.
The element $\beta=at-rs$ satisfies
\[
 \beta^2=ae_0+1,\qquad 2t\beta=a+e_0-b-c.
\]
Since $(w^2-1)/c=b+c+2\sigma t$, we get
\[
 2t(\beta-\sigma)=a+e_0-\frac{w^2-1}{c}.
\]
Put $U=|t|/C$. We have $0.38<U<1.001$ and
$A/C\le B/C\le U^2+C^{-2}$. Hence \eqref{gap:small} gives
\[
 |\beta-\sigma|
 \le\frac{U^2+0.62^2+0.047}{2U}<1.
\]
Thus $\beta=\sigma$, $e_0=0$ and $w^2=ac+1$. From \eqref{gap:gj} we have
$v_4(a)^2=a^2+1$. The two factors $v_4(a)\pm a$ are units and
their difference has modulus $2A\ge2$. Equality in the triangle
inequality forces $v_4(a)=0$ and $a^2=-1$.

Applying $M_{ca}^4$ as in Lemma~\ref{gap:zero} now gives
\begin{equation}\label{gap:last}
 Z=|w|\,|1+8ac+8a^2c^2|,\qquad
 \sqrt{C-1}\le |w|\le\sqrt{C+1}.
\end{equation}
If $\sigma=1$, then \eqref{gap:third} reads $z=(1+4bc)w+2c$.
It follows that
\[
 (8C^2-8C-1)|w|\le(1+4C^2)|w|+2C,
\]
which is impossible for $C\ge100$.
If $\sigma=-1$, we have $|w|\le0.101C$ and $t=w+c$, giving
$B/C\ge0.899^2-C^{-2}>0.8$. Equation \eqref{gap:third} gives
\[
 Z\ge(4BC-1)\,1.899C-2C>6C^3,
\]
whereas \eqref{gap:last} yields $Z<0.82C^3$. This final contradiction
proves the proposition.
\end{proof}

\section{An upper bound for the fifth entry}\label{sec:upper}

Our aim in this section is to obtain a power bound for $E$ in terms of
$D$ when $D$ is sufficiently large relative to $B$.
We use simultaneous Pad\'e approximation, following the general method
of Rickert and Bennett~\cite{Rickert,BennettPade} and its relative
version of Jadrijevi\'c and Ziegler~\cite{JadrjevicZiegler}.
The argument has three steps: a general approximation principle,
the construction of integral Pad\'e forms, and explicit contour
estimates. Unlike the real-parameter case, the nodes here belong to
$\OK$. We therefore establish the estimates in the form required by
our Pell equations; see also \cite{CipuFilipinFujita}.

\begin{lemma}[Simultaneous approximation principle]\label{lem:hp-principle}
Let $\theta_0=1$, and let $\theta_1,\theta_2\in\mathbb C$.
Suppose that $L>P>1$ and that, for every integer $n\ge1$, there is
a matrix $\Gamma_n=(\gamma_{jk}^{(n)})_{0\le j,k\le2}$ over
$\OK$ with nonzero determinant such that
\[
 |\gamma_{jk}^{(n)}|\le2P^n,\qquad
 \left|\sum_{k=0}^2 \gamma_{jk}^{(n)}\theta_k\right|\le3L^{-n}
 \qquad(0\le j,k\le2).
\]
Let $u_0,u_1,u_2\in\OK$ with $u_0\ne0$, and suppose
\[
 \max_{k=1,2}\left|\theta_k-\frac{u_k}{u_0}\right|\le\varepsilon.
\]
If $n$ is the least positive integer for which $L^n\ge6|u_0|$,
then
\[
 \varepsilon\ge\frac{1}{8|u_0|P^n}.
\]
\end{lemma}
\begin{proof}
The vector $(u_0,u_1,u_2)$ is nonzero.  Since $\det\Gamma_n\ne0$,
there is a row $j$ for which
$\Lambda=\sum_{k=0}^2\gamma_{jk}^{(n)}u_k$ is nonzero.
It is an algebraic integer, hence $|\Lambda|\ge1$.  As
$\theta_0=u_0/u_0=1$, the coefficient and remainder bounds give
\[
 1\le|\Lambda|
 \le 3|u_0|L^{-n}+4|u_0|P^n\varepsilon
 \le\frac12+4|u_0|P^n\varepsilon.
\]
Rearranging proves the assertion.  This argument uses only the
lower bound $|\alpha|\ge1$ for nonzero $\alpha\in\OK$; no
ordering or realness assumption on the $\theta_k$ is required.
\end{proof}

For the remaining lemmas put
\[
 \mathcal N=abd,\qquad X=|\mathcal N|=ABD,\qquad
 \mathcal S=\{0,a,b\},\qquad H(z)=z(z-a)(z-b).
\]
For $k\in\mathcal S$ set
\[
 \theta_k=(1+k/\mathcal N)^{1/2},
\]
using the branch holomorphic on $|z|<X$ that equals $1$ at $z=0$.
Thus $\theta_0=1$, $\theta_a^2=1+1/(bd)$ and
$\theta_b^2=1+1/(ad)$.
For $n\ge1$ and $j\in\mathcal S$ define
\begin{equation}\label{up:pade-integral}
 I_j=\frac{1}{2\pi\sqrt{-1}}\int_{|z|=0.99X}
 \frac{(\mathcal N+z)^n(1+z/\mathcal N)^{1/2}}
 {(z-j)H(z)^n}\,dz
 =\sum_{k\in\mathcal S}p_{jk}\theta_k.
\end{equation}
Here $n$ is fixed when $I_j$ and $p_{jk}$ are used.  The identity
on the right follows by the residue theorem.

\begin{lemma}[Integral and independent Pad\'e forms]\label{lem:hp-forms}
For every positive integer $n$, put
\[
 \Delta_n=\bigl(4ab(a-b)^2\bigr)^n.
\]
Then
\begin{equation}\label{up:integral}
 \Delta_n p_{jk}\in\OK\qquad(j,k\in\mathcal S),
\end{equation}
and the matrix $(p_{jk})_{j,k\in\mathcal S}$ is nonsingular.
\end{lemma}
\begin{proof}
\noindent\emph{Integrality.}
Write $\delta_{jk}$ for the Kronecker symbol.  Expanding the
residue at $k$, each summand in $p_{jk}$ is of the form
\[
 \binom{n+1/2}{\ell}(\mathcal N+k)^{n-\ell}
 \prod_{\substack{v\in\mathcal S\\v\ne k}}
 \binom{-n-\delta_{jv}}{u_v}
 (k-v)^{-n-\delta_{jv}-u_v},
\]
where $\ell,u_v\ge0$ and
\[
 \ell+\sum_{v\ne k}u_v=n+\delta_{jk}-1.
\]
In particular $\ell\le n$, and
$4^\ell\binom{n+1/2}{\ell}$ is an integer.  One way to
see this is to expand $(1+4z)^n(1+4z)^{1/2}$ and use
\[
 4^h\binom{1/2}{h}
 =2(-1)^{h-1}
 \left(\binom{2h-2}{h-1}-\binom{2h-2}{h}\right)
 \qquad(h\ge1).
\]
All the other binomial coefficients in the summand are integers.
Moreover,
\[
 n+\delta_{jv}+u_v\le2n-\ell\qquad(v\ne k).
\]
If $k=0$, the factor $\mathcal N^{n-\ell}$ supplies
$(ab)^{n-\ell}$.  The factors $a^n b^n$ in $\Delta_n$
therefore cancel the denominators at $0$.  If $k=a$ or $b$,
the factor $(\mathcal N+k)^{n-\ell}$ supplies $k^{n-\ell}$;
the remaining differences are $\pm(a-b)$, absorbed by
$(a-b)^{2n}$.  Consequently every summand of $\Delta_n p_{jk}$
lies in $\OK$.

\smallskip\noindent\emph{Independence.}
Suppose a nonzero row vector $(\lambda_j)_{j\in\mathcal S}$
gave a linear dependence.  Set
\[
 U(z)=\sum_{j\in\mathcal S}\lambda_j\frac{H(z)}{z-j}.
\]
Then $U$ is a nonzero polynomial of degree at most two, because
$U(j)=\lambda_jH'(j)$.  The differential
\[
 \frac{(\mathcal N+z)^n(1+z/\mathcal N)^{1/2}U(z)}
 {H(z)^{n+1}}\,dz
\]
has zero residue at each point of $\mathcal S$.  The change of
variable $z=\mathcal N(t^2-1)$ makes it rational:
\[
 \frac{2\mathcal N^{n+1}t^{2n+2}
 U\bigl(\mathcal N(t^2-1)\bigr)}
 {H\bigl(\mathcal N(t^2-1)\bigr)^{n+1}}\,dt.
\]
The substitution is unramified at $\pm\theta_k$.  Its coefficient
is even, hence the residues at the negatives of the $\theta_k$
also vanish.  These six points are distinct and are all its
finite poles.  Thus the rational differential has a rational
primitive.  Its coefficient is $O(t^{-4n})$ at infinity, so
we choose the primitive to vanish there.  It is odd and has the form
\[
 \frac{V(t)}{H\bigl(\mathcal N(t^2-1)\bigr)^n},
 \qquad \deg V\le2n+1.
\]
But the differential vanishes to order at least $2n+2$ at $t=0$,
and its denominator is nonzero there, since
\[
 H(-\mathcal N)=-a^2b^2d(1+ad)(1+bd)\ne0.
\]
The primitive vanishes to order at least $2n+3$, forcing
$V=0$.  This makes the original differential zero, and hence
$U=0$, a contradiction.
\end{proof}

\begin{lemma}[Contour estimates and separation]\label{lem:hp-bounds}
Assume $D\ge6\cdot10^{13}$ and $1\le A\le B\le T=(D/60)^{1/6}$.
Put
\[
 R=|a-b|,\quad \mu=\min(A,R),\quad M=\max(A,R),
 \quad P=33DBM^2,\quad L=\frac{X^2}{8.5ABR^2}.
\]
Then, for every positive integer $n$,
\begin{equation}\label{up:est}
 |\Delta_n p_{jk}|\le2P^n,\qquad
 |\Delta_n I_j|\le3L^{-n},
\end{equation}
and
\begin{equation}\label{up:ratio}
 P\le132DT^3,\qquad
 \frac LP=\frac{AD}{280.5R^2M^2}
 \ge\frac{DA^{1/13}}{300T^4}>1.
\end{equation}
In particular $L>P>1$.
\end{lemma}
\begin{proof}
Consider the circle $|z-k|=\mu/2$ about a node
$k\in\mathcal S$.  Its distance to each other node is at least
$\mu/2$; moreover, at least one of $|z|,|z-b|$ is $\ge B/2$.
It follows that
\[
 |H(z)|\ge B\mu^2/8,\qquad |z|\le3B/2.
\]
The residue integral, $X=ABD$ and $B/X\le D^{-1}$ give
\[
 |\Delta_n p_{jk}|
 \le2\left(\frac{32ABR^2X}{B\mu^2}
     \left(1+\frac{3}{2D}\right)\right)^n
 \le2P^n,
\]
where $AR=\mu M$.  On $|z|=0.99X$ we have
$|z-j|\ge0.98X$ for every $j$ and
$|H(z)|\ge0.99(0.98)^2X^3$.  Thus
\[
 |\Delta_n I_j|
 \le\frac{0.99\sqrt{1.99}}{0.98}
 \left(\frac{4\cdot1.99}{0.99(0.98)^2}
       \frac{ABR^2}{X^2}\right)^n
 \le3L^{-n}.
\]
Finally $R,M\le A+T$, $B\le T$, and $A\le T$ imply
$P\le132DT^3$ and the equality for $L/P$.
To obtain its lower bound, note that
\[
 \max_{1\le x\le T}\frac{(T+x)^4}{x^{12/13}T^4}
 \le\max\left\{(1+1/T)^4,\ 16/T^{12/13}\right\}<1.041.
\]
Indeed, the derivative of $(T+x)^4/x^{12/13}$ has the sign of
$10x-3T$, so the maximum is at an endpoint.
Consequently $L/P\ge DA^{1/13}/(300T^4)$.
As $D=60T^6$ and $T\ge100$, the right side is at least
$T^2/5\ge2000$.
\end{proof}

\begin{proposition}\label{prop:upper}
Let $\{a,b,c,d,e\}$ be a Diophantine quintuple in $\OK$ with
$A\le B\le C\le D\le E$.  If
\[
 D\ge6\cdot10^{13},\qquad B\le T=(D/60)^{1/6},
\]
then $E<D^{43}$.
\end{proposition}
\begin{proof}
Set
\[
 \begin{gathered}
 u_0=ab\sqrt{de+1},\\
 u_a=a\sqrt{bd+1}\sqrt{be+1},\qquad
 u_b=b\sqrt{ad+1}\sqrt{ae+1}.
 \end{gathered}
\]
All three are algebraic integers and $u_0\ne0$.  For $k=a,b$
put $v=ab/k$.  The numbers $\theta_k$ defined above satisfy
\[
 \left(\frac{u_k}{u_0}\right)^2
 =\theta_k^2\frac{1+1/(ve)}{1+1/(de)}.
\]
Choose the signs of $u_a,u_b$ so that
$|\theta_k+u_k/u_0|\ge|\theta_k|$.  The difference of squares
then yields
\begin{equation}\label{up:approx}
 \left|\theta_k-\frac{u_k}{u_0}\right|
 \le|\theta_k|\frac{1/(AE)+1/(DE)}{1-1/(DE)}
 \le\frac4{AE}.
\end{equation}
Take the least positive integer $n$ satisfying $L^n\ge6|u_0|$.
By Lemmas~\ref{lem:hp-forms}--\ref{lem:hp-bounds}, the matrices
$(\Delta_np_{jk})$ satisfy Lemma~\ref{lem:hp-principle}.
Its conclusion and \eqref{up:approx} give
\[
 E\le\frac{32|u_0|P^n}{A}.
\]
Since $|u_0|^2\le2A^2B^2DE$, we conclude that
\begin{equation}\label{up:prebound}
 |u_0|\le64AB^2DP^n,\qquad E\le2048B^2DP^{2n}.
\end{equation}
Minimality of $n$ gives $L^{n-1}<6|u_0|$, including $n=1$.
Hence, by \eqref{up:prebound},
\[
 (L/P)^{n-1}<384AB^2DP.
\]
If $n\ge14$, then \eqref{up:ratio} and $D=60T^6$ imply
\[
 \frac{AT^{26}}{5^{13}}
 <384AB^2DP
 \le50688\cdot60^2AT^{17}.
\]
This would give
\[
 T^9<50688\cdot60^2\cdot5^{13}
 =222750000000000000<10^{18},
\]
contrary to $T\ge100$.  Thus $n\le13$.
Finally, \eqref{up:prebound} and $P\le132DT^3$ show that
\[
 \frac{E}{D^{43}}
 \le\frac{2048T^2D(132DT^3)^{26}}{D^{43}}
 =\frac{2048\cdot132^{26}}{60^{16}T^{16}}<0.011<1.
\]
This completes the proof.
\end{proof}

\section{Regularity of the first four entries}\label{sec:large}

\begin{theorem}\label{thm:first}
Let $\{a,b,c,d,e\}$ be a Diophantine quintuple in $\OK$ with
$|a|\le |b|\le |c|\le |d|\le |e|$. Then $\{a,b,c,d\}$ is regular.
\end{theorem}

\begin{proof}
Suppose that $\{a,b,c,d\}$ is irregular.
We first collect the size estimates needed to compare three Pell equations.
If $B\ge100$, Proposition~\ref{prop:gap} gives
$D\ge60 B^3 C^3\ge 6\cdot10^{13}$.
For $B<100$ the same lower bound on $D$ follows from
Lemma~\ref{lem:weak} if $C\ge18821$, since
$9\cdot18821^3>6\cdot10^{13}$, and from
Proposition~\ref{prop:finite} otherwise. Put $T=(D/60)^{1/6}$.
We have
\begin{equation}\label{lg:sizes}
 T\ge100,\qquad B\le T,\qquad
 C\le\frac{D^{1/3}}{2A^{2/3}},\qquad 9D^3<E<D^{43}.
\end{equation}
Indeed, Lemma~\ref{lem:weak} gives the bound on $C$ for $C\ge25$,
and for $C<25$ it follows from $A\le C$ and the lower bound on $D$.
By Lemma~\ref{lem:pair}, some quadruple containing $d,e$ is irregular.
Applying Lemma~\ref{lem:weak} to that quadruple gives the lower bound on
$E$. The upper bound follows from Proposition~\ref{prop:upper}.

\medskip
\noindent\emph{Reduction by even powers.}
Fix $z\in\OK$ with $z^2=1+de$.
For $p\in\{a,b,c\}$ put $P=|p|$, and choose $r_{pd},X_p\in\OK$ with
$r_{pd}^2=1+pd$ and $X_p^2=1+pe$.
For the current pair write $y=X_p$ temporarily.
Choose $\nu^2=pd$ so that $\rho=|r_{pd}+\nu|>1$, and put $\eta=d/\nu$.
Such a choice is possible since $(r_{pd}+\nu)(r_{pd}-\nu)=1$ and
\[
 \rho^2+\rho^{-2}=2(|1+pd|+PD),\qquad
 4PD-3<\rho^2\le4PD+2.
\]
Choose the sign of $y$ so that $U=z+\eta y$ has modulus at least
that of $U'=z-\eta y$. Then $UU'=1-d/p$. Writing $J=|1-d/p|$,
we obtain from \eqref{lg:sizes}
\[
 2D^2<|z|\le |U|\le 2|z|+J/|U|<3D^{22}.
\]
Choose a nonnegative integer $h=h_p$ such that
\[
 \sqrt J/\rho\le |U|\rho^{-2h}\le\sqrt J\,\rho .
\]
We have $h\le22$, since $h\ge23$ would give
$|U|\ge\sqrt J\,\rho^{45}>3D^{22}$.

Write
\[
 M_{dp}=\begin{pmatrix}r_{pd}&d\\p&r_{pd}\end{pmatrix},\qquad
 \binom{W_p}{\widehat X_p}=M_{dp}^{-2h}\binom{z}{y}.
\]
The two linear forms $W_p\pm\eta \widehat X_p$ are respectively
$U(r_{pd}+\nu)^{-2h}$ and $U'(r_{pd}+\nu)^{2h}$. Their product is $1-d/p$.
Moreover, $M_{dp}^2$ has diagonal entries $1+2pd$ and off-diagonal
entries $2dr_{pd},2pr_{pd}$. Hence $W_p\equiv z\pmod{2d}$ and
$\widehat X_p\equiv y\pmod{2p}$. It follows that
\begin{equation}\label{lg:centres}
 W_p^2=1+df_p,\qquad \widehat X_p^2=1+pf_p,\qquad f_p\in\OK .
\end{equation}
The choice of $h$ and the product of the linear forms give
\[
 |W_p|\le\frac{\sqrt J}{2}(\rho+\rho^{-1})
 \le\sqrt{J(PD+1)}\le D+P.
\]
In particular $|f_p|\le D+3C$.

\medskip
\noindent\emph{Coincidence of the reduced first coordinates.}
Suppose $W_p\ne W_q$ for distinct $p,q\in\{a,b,c\}$.
Their congruence modulo $2d$ gives
\[
 W_p=u d+v,\qquad W_q=-u d+v,\qquad u,v\in\OK .
\]
Since $1\le |u|\le1+C/D<\sqrt2$, we have $|u|=1$.
The parallelogram identity gives $|v|^2\le2DC+C^2\le3DC$.
Choose $\epsilon\in\{1,-1\}$ so that
$|\epsilon r_{pd} \widehat X_p+pW_p|\ge P|W_p|$, and put
$L=\epsilon r_{pd} \widehat X_p-pW_p$.
By \eqref{lg:centres},
\[
 2pW_p L+L^2=1+p(d+f_p-p).
\]
Thus $|L|\le (1+P(2D+4C))/(P(D-|v|))<3$.
Substituting $W_p=ud+v$ and $df_p=W_p^2-1$ gives
\[
 2uL-1-u^2
 =\frac{1-L^2}{pd}-\frac{p}{d}
    +2(u-L)\frac v d+\frac{v^2-1}{d^2}.
\]
The right hand side has modulus at most
$(11+4C)/D+8\sqrt{3C/D}<1$ by \eqref{lg:sizes}.
The left hand side belongs to $\OK$, so $L=(u+u^{-1})/2$.
In particular $L$ is a real algebraic integer in $K$, and
$L\in\{-1,0,1\}$. The corresponding value for $q$ is $-L$.

If $u=\pm1$, then $L=u$ and substitution in the equation for $L$
gives $v^2=1+pd$. The same calculation gives $v^2=1+qd$,
which is impossible. Otherwise $u^2=-1$ and both values of $L$
are zero. Hence $f_p=p-d-1/p$ and $f_q=q-d-1/q$, so $p,q$ are units.
Subtracting the two expressions for $f_p,f_q$ gives
$4uv=p-1/p-q+1/q$, whence $|v|\le1$.
Since $d\mid v^2-1$, we have $v^2=1$.
Now $p-1/p=2uv$ and $q-1/q=-2uv$ yield
$(p-uv)^2=(q+uv)^2=0$. This would make $1+pq=2$ a square in
$\Q(\sqrt{-1})$, a contradiction.

We may therefore write $W_p=W$ and $f_p=f$ for all three choices of $p$.
Put $f_*=\max(1,|f|)$. We claim that
\begin{equation}\label{lg:fstar}
 f_*\le D^{1/3}/(2A^{2/3}).
\end{equation}
This holds for $|f|\le C$ by \eqref{lg:sizes}.
If $|f|>C$, then $f\ne d$, since $(W-d)(W+d)=1$ would give $D\le1$.
Thus $\{a,b,c,d,f\}$ is a quintuple. By Lemma~\ref{lem:pair} some
quadruple containing $d,f$ is irregular.
If $|f|\ge D$, Lemma~\ref{lem:weak} gives $|f|>9A^2D^3$,
contrary to $|f|\le D+3C$. Hence $|f|<D$.
For $|f|\ge25$ we now get $D>9A^2|f|^3$ by the same lemma, and for $|f|<25$
the claim follows from $A\le C<|f|$.

\medskip
\noindent\emph{Bounds on the indices.}
We only need the equations for $p=a,b$ from now on.
In the notation of the reduction, both $W\pm\eta \widehat X_p$ have modulus
at most
\[
 \sqrt{Df_*+1}+\sqrt{D/P}\sqrt{Pf_*+1}
 \le 2.42\sqrt{Df_*}.
\]
Their product has modulus at least $D/P-1$. Each factor therefore
has modulus at least $0.41\sqrt D/(P\sqrt{f_*})$.
Since $0\le h_p\le22$, the bounds on $\rho^2$ imply
$0.999<\rho^{2h_p}/(4PD)^{h_p}<1.001$.
If $h_p\le1$, we obtain
$|U|<10TD\sqrt{Df_*}<2D^2$ by \eqref{lg:fstar}, which is impossible.
Also $|U'|/|U|=J/|U|^2<0.02$. As $2z=U+U'$, it follows that
\begin{equation}\label{lg:growth}
 2\le h_p\le22,\qquad
 \frac{\sqrt D}{8P\sqrt{f_*}}(4PD)^{h_p}
 \le |z|\le 2\sqrt{Df_*}(4PD)^{h_p}.
\end{equation}

\medskip
\noindent\emph{An exact equality.}
Expanding $(M_{dp}^2)^{h_p}$ modulo $2d^2$ in its first row gives
\[
 z\equiv W+2d\,Y_p\pmod{2d^2},\qquad
 Y_p=h_p^2pW+h_p r_{pd} \widehat X_p.
\]
Indeed, if $M_{dp}^2=I+2\mathsf B$, the first row of $\mathsf B$ is $(pd,dr_{pd})$,
that of $\mathsf B^2$ is $(pd,0)$ modulo $d^2$, and the first row of $\mathsf B^3$
vanishes modulo $d^2$. Therefore $d\mid Y_a-Y_b$. By \eqref{lg:growth},
\[
 |Y_p|\le484P\sqrt{Df_*+1}
       +22\sqrt{PD+1}\sqrt{Pf_*+1}<516P\sqrt{Df_*}.
\]
The maximum of $(A+T)/A^{1/3}$ on $1\le A\le T$ is
$\max(1+T,2T^{2/3})=1+T$. It follows from \eqref{lg:fstar} that
\[
 \frac{|Y_a-Y_b|}{D}\le
 \frac{516(A+T)}{\sqrt2\,D^{1/3}A^{1/3}}
 \le\frac{516(1+T)}{\sqrt2\,60^{1/3}T^2}<0.942.
\]
Consequently $Y_a=Y_b$.

First let $f=0$. Then $W^2=\widehat X_a^2=\widehat X_b^2=1$.
Write $S_p=h_p r_{pd} \widehat X_p/W$ and $H=h_b^2b-h_a^2a$.
The equality just proved and the difference of the squares of
$S_a,S_b$ yield
\[
 S_a-S_b=H,\qquad H(d+S_a+S_b)=h_a^2-h_b^2.
\]
Since $D-44\sqrt{TD+1}>484$, we must have $H=0$.
This gives $h_a=h_b$ and then $a=b$, a contradiction.

Suppose now that $|f|\ge1$. In particular $W\ne0$.
For $p=a,b$ we have
\[
 |r_{pd} \widehat X_p/W|\le
 \sqrt{\frac{(PD+1)(P|f|+1)}{D|f|-1}}\le P+0.51,
\]
where the last estimate follows from $1\le P\le T$ and
$\sqrt{P^2+P/|f|}\le P+1/2$.
If the two indices are different, choose $\{p,q\}=\{a,b\}$
so that $h_{+}=h_p>h_{-}=h_q$, and put $Q=|q|$.
Using $Y_p/W=Y_q/W$ we obtain
\[
 h_{-}(h_{-}-1)Q\le h_{+}(h_{+}+1)P+0.51(h_{+}+h_{-}).
\]
Since $h_{-}\ge2$ and $P\ge1$, this implies
\begin{align*}
 h_{-}\log(Q/P)
 &\le 2h_{-}\log(h_{+}/h_{-})+h_{-}\log(1+1/h_{+})\\
 &\quad -h_{-}\log(1-1/h_{-})
 \qquad+\frac{0.51h_{-}(h_{+}+h_{-})}{h_{+}(h_{+}+1)P}\\
 &\le 2(h_{+}-h_{-})+1+\frac{h_{-}}{h_{-}-1}+1.02
 \le 7(h_{+}-h_{-}).
\end{align*}
Comparing the lower bound in \eqref{lg:growth} for $p$ with the
upper bound for $q$ gives
\[
 (4D)^{h_{+}-h_{-}}\le 16 |f| P^{1-(h_{+}-h_{-})}(Q/P)^{h_{-}}
             \le16|f|\exp(7(h_{+}-h_{-})).
\]
It follows that $D\le4\exp(7)|f|$, contrary to \eqref{lg:fstar}.

\medskip
\noindent\emph{Equal indices.}
We are left with $h_a=h_b=h$. Put $V_p=r_{pd} \widehat X_p$.
The equality $Y_a=Y_b$ and the factorization of $V_b^2-V_a^2$ give
\begin{equation}\label{lg:sumdiff}
 V_b-V_a=h(a-b)W,\qquad
 hW(V_b+V_a)=-d-f-(a+b)df .
\end{equation}
Multiplying the second equation by $f$ and using $df=W^2-1$ gives
$W\mid f^2-(a+b)f-1$. Here $|f|\ge1$ and
$|W|^2=|1+df|\ge D|f|-1$. By \eqref{lg:fstar},
\begin{align*}
 \frac{|f^2-(a+b)f-1|}{|W|}
 &\le\frac{|f|^2+2T|f|+1}{\sqrt{D|f|-1}}\\
 &\le\frac{1}{\sqrt{1-D^{-1}}}
 \left(\frac{1}{2\sqrt2}
 +\frac{\sqrt2}{60^{1/3}T}
 +\frac{1}{\sqrt D}\right)<0.36<1.
\end{align*}
The last inequality uses $T\ge100$ and $D\ge6\cdot10^{13}$.
Since $W$ divides the algebraic integer in the numerator,
its quotient is an algebraic integer of modulus less than one,
hence zero. Thus $f^2-(a+b)f-1=0$.
In particular $f$ is a unit. The second equation in \eqref{lg:sumdiff}
now reduces to $h(V_b+V_a)=-fW$, so $W\mid 2hV_p$ for both $p=a,b$.
Squaring and reducing modulo $W^2$ yields
\[
 W^2\mid 4h^2(1+pf)(1-p/f).
\]
The right hand side has modulus at most
$4\cdot22^2(1+T)^2<D-1\le |W|^2$.
Thus $a,b\in\{f,-1/f\}$. Since $a\ne b$, one of them equals $f$,
so $1+f^2$ is a square, say $x^2$. Then $(x-f)(x+f)=1$.
Both factors have modulus one, and $|f|=1$ implies $x=0$
by the parallelogram identity. Hence $f=-1/f$, again contradicting
$a\ne b$. This proves the theorem.
\end{proof}

\section{A common Pell reduction}\label{sec:common}

\begin{theorem}\label{thm:second}
No regular Diophantine quadruple in $\OK$ extends to a Diophantine
quintuple in $\OK$.
\end{theorem}

We now start the proof of Theorem~\ref{thm:second} independently of
Theorem~\ref{thm:first}. By Proposition~\ref{prop:top}, a regular
quadruple contained in a quintuple has to be the quadruple
$\mathcal A=\{a,b,c,d\}$ obtained by deleting the largest entry $e$.
By Lemma~\ref{lem:nounits}, $D\ge6$ and at most one entry is a unit.
For $p\in\mathcal A$ fix $X_p^2=1+pe$, and write $z=X_d$.

\begin{lemma}\label{lem:common}
There exist $f\in\OK$ and roots $r_p^2=1+pf$ for $p\in\mathcal A$
such that
\begin{equation}\label{eq:common}
 |f|<0.52D,\qquad X_p\equiv r_p\pmod{2p}\quad(p\in\mathcal A).
\end{equation}
Either $f=0$, or after simultaneous negation and relabelling we have
$K=\Q(\sqrt{-1})$ and $f=a=\sqrt{-1}$.
\end{lemma}

\begin{proof}
Fix $p\in\{a,b,c\}$ and write $P=|p|$, $r_{pd}^2=1+pd$.
Apply Lemma~\ref{lem:reduce} to $(z,X_p)$ with
$M_{dp}=\left(\begin{smallmatrix}r_{pd}&d\\p&r_{pd}\end{smallmatrix}\right)$.
The reduced vector $(Z_0,Y_0)^{\mathsf T}=M_{dp}^{-n}(z,X_p)^{\mathsf T}$
has parameter $f_0$, so $Z_0^2=1+df_0$ and $Y_0^2=1+pf_0$.
Since $\rho+\rho^{-1}\le2\sqrt{1+PD}$, we have
\[
 |Z_0|^2\le\frac{(1+D/P)(1+\sqrt{1+PD})}{2}
 \le\frac{(D+1)(1+\sqrt{D+1})}{2}.
\]
The last inequality follows by writing
$(1+D/P)\sqrt{1+PD}=(\sqrt P+D/\sqrt P)\sqrt{D+1/P}$
and using $1\le P\le D$.
It follows for $D\ge6$ that $|Z_0|<0.7D$ and $|f_0|<0.39D$.

We need an even number of steps. For even $n$ we already have
a first coordinate of modulus less than $0.7D$. For odd $n$ consider
both neighbours with first coordinates $r_{pd} Z_0\pm dY_0$.
We first suppose $f_0Y_0\ne0$. Let $\lambda$ be the smaller in
modulus of the two first coordinates divided by $d$. Their product
after division by $d$ in each coordinate is $-1+\eta$, where
\[
 \eta=(p+f_0)/d+1/d^2,\qquad
 |\eta|\le\min\left(1.42,\frac{|Y_0|^2+2}{6}+\frac1{36}\right).
\]
Indeed $P|f_0|\le|Y_0|^2+1$ and $P,|f_0|\ge1$.
Neither coordinate is zero since $d$ is a nonunit.
For $t=|\lambda|$ we have $t^2\le1+|\eta|$ and
\[
 2Y_0=\pm\bigl(\lambda+(1-\eta)/\lambda\bigr).
\]
Put $l=|Y_0|^2$. If $l\ge3$ and $t\ge0.7$, then
$t\le\sqrt{2.42}<\sqrt l$ and
\[
 0.7(2\sqrt l-0.7)\le t(2\sqrt l-t)\le 1+|\eta|.
\]
This contradicts the preceding bound for $l=3,4$ and for $l\ge5$.
If $l=1,2$, then $Y_0$ is nonreal since $f_0\ne0$.
Thus $|\operatorname{Im}Y_0|\ge\sqrt3/2$. Taking imaginary parts yields
\[
 \sqrt3\,t\le |1-t^2|+25/36 .
\]
For $0.7\le t\le1$ the right side is at most $0.51+25/36<0.7\sqrt3$.
For $t\ge1$ it is at most $50/36<\sqrt3$. This proves $t<0.7$.

Call an even-step representative with first coordinate of modulus
less than $0.7D$ a short representative. Two exceptional situations
remain when $n$ is odd.

\smallskip
\noindent\emph{The case $Y_0=0$.}
Then $pf_0=-1$, so there is at most one such $p$.
The neighbouring first coordinate is $r_{pd} Z_0$. Since
$pf_0=-1$,
\[
 (r_{pd}Z_0)^2=(1+pd)(1-d/p)
                =(d+1/p)(p-d),
\]
and $|p|=1$, the two factors on the right have moduli in
$[D-1,D+1]$. Consequently
$D-1\le|r_{pd}Z_0|\le D+1$.

\smallskip
\noindent\emph{The case $f_0=0$.}
The two first coordinates are $\sigma r_{pd}\pm d$ for some sign
$\sigma$. If this happens for two entries $p,q$, there are signs
such that $S=\pm r_{pd}$, $S'=\pm r_{qd}$ satisfy $S-S'=2ud$ with
$u\in\OK\setminus\{0\}$, since both representatives are congruent
to $z$ modulo $2d$. With $v=(S+S')/2=S-ud$ we obtain
\[
 |v|^2+|u|^2D^2=(|S|^2+|S'|^2)/2\le D^2+1.
\]
Thus $|u|=1$, $|v|\le1$ and $d\mid v^2-1$. Hence $v=\pm1$,
and $p,q=u^2d\pm2uv$ in the two orders. The mean of their squared
moduli is $D^2+4$, a contradiction.

\smallskip
There is consequently at least one short representative among the
three pairs. All short representatives have the same first coordinate
$W$, since each is congruent to $z$ modulo $2d$. The first exceptional
situation is impossible because the distance from $r_{pd}Z_0$ to $W$
would be strictly between $0$ and $2D$. In the second situation,
\[
 \upsilon=(W-\sigma r_{pd})/d\equiv1\pmod2,\qquad
 |\upsilon|\le0.7+\sqrt{1+D^{-2}}<\sqrt3 .
\]
Its norm is an odd positive integer, so $\upsilon$ is a unit.
A unit congruent to $1$ modulo $2$ is $\pm1$, by the triangle
inequality applied to $\upsilon-1$. Hence $W$ occurs among the two
neighbours for this pair as well.

Every pair now has an even-step representative with first coordinate
$W$. Set $r_d=W$, $f=(W^2-1)/d$ and take $r_p$ to be the respective
second coordinate. This gives \eqref{eq:common}, since
$|f|\le0.49D+1/D<0.52D$.
If $f\notin\{0,a,b,c\}$ then $\{a,b,c,f,d\}$ is a quintuple containing
the regular quadruple $\mathcal A$ with a largest entry $d$.
This contradicts Proposition~\ref{prop:top}.
If $f=p\in\{a,b,c\}$, then $(r_p-p)(r_p+p)=1$.
Both factors have modulus one, and their difference has modulus
$2|p|\ge2$. It follows that $r_p=0$ and $p^2=-1$.
Negating all entries and $f$ if necessary gives the stated normalization.
\end{proof}

\begin{lemma}[Uniqueness of the compatible square-root sign]
\label{lem:sign-rigidity}
Let $p\in\OK$ be a nonunit and suppose
$w^2=1+pf$ with $w,f\in\OK$.  If $Z\in\OK$ satisfies
$Z^2=w^2$ and $Z\equiv w\pmod{2p}$, then $Z=w$.
\end{lemma}
\begin{proof}
The relation $w^2\equiv1\pmod p$ implies $p\nmid w$.
Since $Z^2=w^2$ in an integral domain, $Z=\pm w$.  The choice
$Z=-w$ would give $2p\mid2w$ and hence $p\mid w$, a
contradiction.
\end{proof}

\section{Compatibility on all six pairs}\label{sec:edges}

The preceding section gives a common initial parameter for the three
pairs containing $d$. We shall show that the same parameter can be used
for the other three pairs. First we record the effect of changes of
sign on the parity of the Pell indices.

\begin{lemma}[Sign invariance of Pell representations]\label{lem:sign-matrix}
Let $r_{pq}^2=1+pq$ and
$M_{pq}(r_{pq})=\left(\begin{smallmatrix}r_{pq}&p\\q&r_{pq}\end{smallmatrix}\right)$.
For $\varepsilon_p,\varepsilon_q\in\{\pm1\}$ put
$D_{\varepsilon}=\operatorname{diag}(\varepsilon_p,\varepsilon_q)$.
For every integer $n$,
\[
 D_{\varepsilon} M_{pq}(r_{pq})^n=M_{pq}(r_{pq})^{\varepsilon_p\varepsilon_q n}D_{\varepsilon},
 \qquad M_{pq}(-r_{pq})^{2n}=M_{pq}(r_{pq})^{-2n}.
\]
Thus changing either coordinate sign, or the choice of $r_{pq}$,
preserves the parity of a Pell exponent.
\end{lemma}
\begin{proof}
Direct multiplication gives $D_{\varepsilon}M_{pq}(r_{pq})D_{\varepsilon}=M_{pq}(r_{pq})$ when the signs
agree and $D_{\varepsilon}M_{pq}(r_{pq})D_{\varepsilon}=M_{pq}(r_{pq})^{-1}$ otherwise.  Also
$M_{pq}(-r_{pq})=-M_{pq}(r_{pq})^{-1}$.  The identities follow by taking powers.
\end{proof}

We keep $f,r_p,X_p$ from Lemma~\ref{lem:common}. For any two entries
$p,q\in\mathcal A$ take $P=|p|\ge Q=|q|$ and $r_{pq}^2=1+pq$.
The larger entry is a nonunit by Lemma~\ref{lem:nounits}. Apply
Lemma~\ref{lem:reduce} with an even exponent to $(X_p,X_q)$.
Write the resulting vector as $(Z,Y)$ and its parameter as $g$.
We have
\begin{align}
 Z&\equiv r_p\pmod{2p},\qquad Y\equiv r_q\pmod{2q},\label{eq:reduced}\\
 |Z|^2&\le L(p,q):=\frac{|p-q|}{2Q}\bigl(|1+pq|+PQ+1\bigr)
 \le 2P^2+2.\label{eq:short}
\end{align}
The last bound follows from $Q+1/Q\le P+1/P$.
By Lemma~\ref{lem:sign-rigidity}, the reduced parameter equals $f$
if and only if $Z=r_p$: the forward implication uses $P>1$ and
the fixed congruence \eqref{eq:reduced}, while the reverse
implication follows from $Z^2=1+pg$.  Otherwise
\eqref{eq:reduced} and \eqref{eq:short} give
\begin{equation}\label{eq:lower}
 2P\le\sqrt{2P^2+2}+|r_p|.
\end{equation}
We examine the few possibilities left by this inequality.

\begin{lemma}\label{lem:zeroedges}
When $f=0$ we may choose the roots $X_p$ at the nonunit entries
once and for all, with $X_p\equiv1\pmod{2p}$, so that each pair has
the representation \eqref{loc:pair} for some $m\ne0$.
\end{lemma}
\begin{proof}
Change each sign so that $r_p=1$ in \eqref{eq:common}, changing
$X_p$ with it. For each pair the reduction is performed after these
choices. If $g=0$, then $Z,Y$ are signs. By \eqref{eq:reduced} the
sign is $+1$ at every nonunit. If the second entry is a unit and
its reduced sign is negative, replacing the even exponent by its
negative changes the initial vector $(1,-1)$ to $(1,1)$ at the cost
of negating the final second coordinate. This follows directly from
\eqref{eq:matrix}. Thus a zero parameter gives the stated representation.
The exponent cannot be zero since $e\ne0$.

If $Z\ne1$, then \eqref{eq:lower} gives $P^2\in\{2,3,4\}$.
Write $Z=1+2pv$. The inequality
$|v|\le(1+\sqrt{2P^2+2})/(2P)<\sqrt2$ gives $|v|=1$.
Now
\[
 1+4P^2+2\operatorname{Tr}_{K/\Q}(pv)\le2P^2+2.
\]
Using $|\operatorname{Tr}_{K/\Q}(pv)|\le2P$ leaves respectively
\[
\begin{array}{ccc}
\toprule
 P^2&pv&|Z|^2\\
\midrule
 2&-1\pm \sqrt{-1}&5\\
 3&(-3\pm\sqrt{-3})/2&7\\
 4&-2&9\\
\bottomrule
\end{array}
\]

For $P^2=2$ we are in $\Z[\sqrt{-1}]$. If $Q=1$ the possible values
$\pm \sqrt{-1},2\pm \sqrt{-1}$ of $1+pq$ are not squares. For $Q^2=2$ the only
possibility is $pq=-2$, giving $L(p,q)\le4$.

For $P^2=3$ we are in the Eisenstein ring. There are no elements of
norm $2$. If $Q=1$, the norm of $1+pq$ is $1,4$ or $7$, and only
$1$ is possible for a square in this ring. Thus $L(p,q)<7$.
If $Q^2=3$, then $pq$ is three times a unit. The six possibilities
give only $pq=3$ for a square $1+pq$. Unless $p=-q$ we have
$|p-q|\le3$ and $L(p,q)\le 4\sqrt3<7$. The exceptional pair is
$\{p,q\}=\{\sqrt{-3},-\sqrt{-3}\}$.

For $P^2=4$, the preceding classification gives $pv=-2$,
where $v$ is a unit. Thus $p=-2v^{-1}$ and $2\mid p$;
this conclusion does not follow from $\operatorname{N}_{K/\Q}(p)=4$ alone.
Since $r_{pq}^2\equiv1\pmod2$, the trace
of $r_{pq}$ is even and its norm $k$ is odd. Write $r_{pq}=m+n\sqrt{-\kappa}$
with $\kappa$ the field radicand and $m,n\in\Z$. Then
\[
 k\in\{1,3,5\},\qquad 4Q^2=\operatorname{N}_{K/\Q}(r_{pq}^2-1)=(k+1)^2-4m^2.
\]
If $k=1$ we get $Q=1$ and $L(p,q)\le6$.
If $k=5$ then $m^2\le4$ gives $Q^2\ge5$.
If $k=3$ then $Q^2=4-m^2$. Since $1\le Q\le P=2$
and $m\in\Z$, necessarily $Q^2\in\{3,4\}$. In either case
\[
 L(p,q)\le4+Q+4/Q<9=|Z|^2,
\]
again a contradiction.

It remains to exclude the exceptional pair $p=-q=\sqrt{-3}$ with
$Z\ne1$. Here $Z=-2\pm\sqrt{-3}$ and $g=\pm4$.
Every choice of roots of $1+pg,1+qg$ is obtained from a pair of signs
by one step of \eqref{eq:matrix} or its inverse, up to changing a
coordinate sign. More explicitly, $M_{pq}(1,1)^{\mathsf T}$ with $r_{pq}=2$
gives $(2+p,2+q)^{\mathsf T}$, and $M_{pq}^{-1}$ gives $(2-p,2-q)^{\mathsf T}$.
Negating one coordinate conjugates $M_{pq}$ to $M_{pq}^{-1}$.
Thus the original parameter satisfies, for an odd integer $j$,
\[
 e=\pm 2P_j(2)Q_j(2)\equiv4\pmod8.
\]
Indeed $P_j(2)\equiv2\pmod4$ and $Q_j(2)$ is odd, by the recurrence
with coefficient $4$.

For a third entry $x\in\mathcal A$, write $U^2=1+px$, $V^2=1-px$.
The residue field modulo $2$ is $\mathbb F_4$. Hence $U\equiv V\pmod2$,
and substituting $V=U+2w$ in $U^2+V^2=2$ gives $U^2\equiv1\pmod2$.
Thus $x\equiv0\pmod2$. The pair $p,x$ has already been shown to
have zero parameter after even reduction. With $r_{px}^2=1+px$ we get
\[
 e/4=P_{2m}(r_{px})P_m(r_{px})Q_m(r_{px})
       +(p+x)P_m(r_{px})^2Q_m(r_{px})^2 .
\]
Here $r_{px}\equiv p\equiv1\pmod2$, $P_j(r_{px})\equiv1\pmod2$ and
$Q_m(r_{px})\equiv m\pmod2$. The right side vanishes modulo $2$,
contradicting $e\equiv4\pmod8$. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:gaussedges}
When $f=\sqrt{-1}$, each pair in $\mathcal A$ is obtained from a vector of
roots of $1+\sqrt{-1}p,1+\sqrt{-1}q$ by an even power of \eqref{eq:matrix},
except that the pair $\{\sqrt{-1},-3\sqrt{-1}\}$ may require an odd power.
\end{lemma}
\begin{proof}
If $g\ne \sqrt{-1}$, then $Z\ne r_p$ and \eqref{eq:lower} with
$|r_p|\le\sqrt{1+P}$ yields $P^2<18$. Indeed
$\sqrt{2+2/P^2}+\sqrt{1+P}/P$ is decreasing and is less than $2$
at $P=\sqrt{18}$. Both initial roots have norm at most $5$.
Listing $p=\sqrt{-1}(1-r_p^2)$ for Gaussian integers $r_p$ of norm
$0,1,2,4,5$ and keeping $0<|p|^2<18$ gives precisely
\[
 \sqrt{-1},\quad 2\sqrt{-1},\quad 2+\sqrt{-1},\quad -2+\sqrt{-1},\quad -3\sqrt{-1}.
\]
Testing $1+pq$ gives the following possibilities. The right column
is a lower bound for $|Z|^2$ if $Z\ne r_p$.
\[
\begin{array}{ccc}
\toprule
 \{p,q\}&L(p,q)&(2P-|r_p|)^2\\
\midrule
 \{2\sqrt{-1},\sqrt{-1}\}&2&9\\
 \{\pm2+\sqrt{-1},\sqrt{-1}\}&3+\sqrt5&(2\sqrt5-\sqrt2)^2\\
 \{2+\sqrt{-1},-2+\sqrt{-1}\}&4\sqrt5&(2\sqrt5-\sqrt2)^2\\
 \{-3\sqrt{-1},\sqrt{-1}\}&16&16\\
\bottomrule
\end{array}
\]
Only the last row allows equality. It forces $Z=\pm4$,
$g=5\sqrt{-1}$ and $Y=\pm2\sqrt{-1}$. With $p=-3\sqrt{-1}$, $q=\sqrt{-1}$, $r_{pq}=2$, applying $M_{pq}$
or $M_{pq}^{-1}$ to $(\pm2,0)^{\mathsf T}$ gives precisely these four
vectors. This supplies the odd power in the assertion.
\end{proof}

\section{The zero initial value}\label{sec:local}

The six representations of the fifth element impose restrictions at every
prime above \(2\). We first determine the residues of the four original
elements. We then compare the recurrences with their conjugates.

\begin{proposition}\label{prop:zero}
Let \(a,b,c,d\) form a regular Diophantine quadruple in \(\OK\), with at
most one unit and with \(1+pq\ne0\) for distinct \(p,q\) in
\(\mathcal A=\{a,b,c,d\}\). Suppose that a fifth element \(e\) extends
this quadruple. For each nonunit \(p\in\mathcal A\), fix a root
\(X_p^2=1+pe\) with \(X_p\equiv1\pmod{2p}\).
It is impossible that for each pair \(p,q\) there exist
\(\varrho\in\OK\), \(\varrho^2=1+pq\), and a nonzero integer \(m=m_{pq}\) such that
\begin{equation}\label{loc:pair}
  P_{2m}(\varrho)+pQ_{2m}(\varrho),\qquad P_{2m}(\varrho)+qQ_{2m}(\varrho)
\end{equation}
are roots of \(1+pe\) and \(1+qe\), respectively, with the fixed signs
at the nonunit entries.
\end{proposition}

We assume these representations throughout this section. We call a
pair of elements of \(\mathcal A\) an edge. A unit without further
qualification means a unit of \(\OK\). If both signs of a root at \(p\)
satisfied the required congruence, then \(2p\mid2\). Thus the sign is
indeed unique at a nonunit.

For a fixed labelling $a,b,c,d$, choose the classical roots
$r^2=1+ab$, $s^2=1+ac$ and $t^2=1+bc$.  Regularity gives
\begin{align}
  d&=a+b+c+2abc\pm2rst,\label{loc:reg}\\
  d-c&=a-b+2b(1+ac)\pm2rst,\label{loc:diff}\\
  r_{ad}&=\pm rs\pm at.\label{loc:roots}
\end{align}
In particular \(a+b+c+d\equiv0\pmod2\). The signs in \eqref{loc:roots} are chosen as needed.  The same
identities hold after relabelling the four entries, with $r,s,t$
chosen for the corresponding triple.

\subsection{The common value of the six recurrences}

For \(m\ne0\) put
\[
  G_m(Y)=\frac{Q_m(2Y-1)}{m},\qquad
  R_m(X)=\frac{Q_{2m}(X)}{2m}=XG_m(X^2).
\]
Here and below congruences for polynomials over \(\Z_{(2)}\) are
coefficientwise. We have
\begin{equation}\label{loc:G}
  G_m(Y)\in 1+2(Y-1)\Z_{(2)}[Y],
  \qquad R_m(X)\equiv X\pmod2.
\end{equation}
Indeed, for \(m>0\) the binomial theorem gives
\[
 \frac{Q_m(Z)}{m}
 =\sum_{0\le 2j\le m-1}
 \frac{\binom{m-1}{2j}}{2j+1}Z^{m-1-2j}(Z^2-1)^j .
\]
Substitute \(Z=2Y-1\) and use \(Q_{-m}=-Q_m\) for negative indices.

Squaring either expression in \eqref{loc:pair} gives
\[
 e=2P_{2m}(\varrho)Q_{2m}(\varrho)+(p+q)Q_{2m}(\varrho)^2 .
\]
Since \(Q_{2m}=2P_mQ_m\), we have \(F=e/4\in\OK\), and
\begin{equation}\label{loc:F}
 F=mR_{2m}(\varrho)+m^2(p+q)R_m(\varrho)^2 .
\end{equation}
For a nonunit \(p\) the doubling formulas also give
\begin{equation}\label{loc:U}
 \begin{aligned}
 U_p=\frac{X_p+1}{2}&=P_m(\varrho)\bigl(P_m(\varrho)+pQ_m(\varrho)\bigr)\\
 &\equiv
 \begin{cases}
  1 &\text{if \(m\) is even},\\
  \varrho(\varrho+p)&\text{if \(m\) is odd}
 \end{cases}
 \pmod2 .
 \end{aligned}
\end{equation}
Indeed, modulo \(2\) the pair \((P_m,Q_m)\) is \((1,0)\) or
\((\varrho,1)\) according to the parity of \(m\).
The left side of \eqref{loc:U} is the same on all edges incident to \(p\).

Fix a prime \(\mathfrak p\mid2\) and a local uniformizer
\(\pi\). Write \(v_{\mathfrak p}\) for the discrete valuation
normalized by \(v_{\mathfrak p}(\pi)=1\), and put
\(h=v_{\mathfrak p}(2)\).
Until the local cases have been combined, congruences refer to
\((\OK)_{\mathfrak p}\). Put \(k_{pq}=v_2(m_{pq})\) and
\(\ell=\max_{p,q} k_{pq}\). By \eqref{loc:G} and \eqref{loc:F},
\[
 \frac{F}{m\varrho}=G_{2m}(\varrho^2)+m(p+q)\varrho G_m(\varrho^2)^2 .
\]
In particular, without an assumption on the parity of $m$,
\begin{equation}\label{loc:unconditional}
 \frac{F}{m\varrho}\equiv1+(m\bmod2)(p+q)\varrho\pmod2.
\end{equation}
Thus $v_{\mathfrak p}(F)\ge hk_{pq}+v_{\mathfrak p}(\varrho)$.  If $m$ is even or
$v_{\mathfrak p}(p+q)+v_{\mathfrak p}(\varrho)\ge h$, the second term on the right of
\eqref{loc:unconditional} vanishes, and we have the stronger conclusion
\begin{equation}\label{loc:valuation}
 v_{\mathfrak p}(F)=hk_{pq}+v_{\mathfrak p}(\varrho),\qquad
 \frac{F}{2^{k_{pq}}\varrho}\equiv1\pmod2 .
\end{equation}
The modulus \(2\) in the second assertion will be important when \(2\)
ramifies.

\subsection{The possible residues at a prime above 2}

\begin{lemma}\label{loc:units}
The number of local units in \(\mathcal A\) is either zero or two.
If none is a local unit, all four belong to \(2(\OK)_{\mathfrak p}\)
and every \(k_{pq}\) equals \(\ell\).
If \(p,q\) are the local units and \(x,y\) the other two elements, then
\begin{gather}
 p\equiv q\equiv1\pmod2,\qquad x\equiv y\equiv0\pmod4,
 \qquad pq\equiv-1\pmod4,\label{loc:mixed1}\\
 k_{xy}=\ell>k_{pq},\qquad F/2^\ell\equiv1\pmod2,
 \qquad r_{pq}\equiv0\ \text{or}\ 2\pmod4 .\label{loc:mixed2}
\end{gather}
\end{lemma}

\begin{proof}
The sum of the four elements is zero modulo \(2\), which excludes
exactly one local unit.

\smallskip
\noindent\emph{Three local units.}
The residue field must be \(\mathbb F_4\), and the residues must be
\(p=1,q=\omega,u=\omega^2,x=0\), where \(\omega^2+\omega+1=0\).
Interchanging the two primitive cube roots if necessary, take \(q\)
to be a nonunit of \(\OK\). The edge \(qu\) gives \(F\equiv0\pmod2\).
On \(qx\) an odd index would give \(F\equiv1+\omega\ne0\pmod2\).
Thus \(m_{qx}\) is even, \(U_q\equiv1\) and
\(F/2^{k_{qx}}\equiv1\pmod2\). On \(pq\) we have
\(r_{pq}\equiv\omega\pmod2\). An odd index would give \(U_q\equiv0\).
An even index would give \(k_{pq}=k_{qx}\) and
\(F/2^{k_{pq}}\equiv\omega\pmod2\). Both are impossible.

\smallskip
\noindent\emph{Four local units.}
Suppose first that \(2\) is unramified. Two entries, say \(a,b\),
are equal modulo \(2\). Then \(s\equiv t\pmod2\), whence
\(c(a-b)\equiv0\pmod4\) and \(a\equiv b\pmod4\).
But \(r\equiv1+a\pmod2\) implies
\(1+ab\equiv1+2a+a^2\pmod4\), a contradiction.

Now let \(h=2\). All entries have residue \(1\) modulo \(\pi\).
Write
\[
 t_{ij}=v_{\mathfrak p}(1+ij)=2v_{\mathfrak p}(r_{ij})\ge2,\qquad t_{\min}=\min_{i,j}t_{ij}.
\]
Equation \eqref{loc:valuation} applies on every edge, so all \(t_{ij}\)
are congruent modulo \(4\). For any two edges with the same valuation, the
ratio of their roots is \(1\) modulo \(2\). The ratio of their squares
is therefore \(1\) modulo \(4\). In particular,
\begin{equation}\label{loc:clusters}
 t_{ij}=t_{ik}=\mu\quad\Longrightarrow\quad v_{\mathfrak p}(j-k)\ge\mu+4 .
\end{equation}
If both \(t_{ij},t_{ik}\) exceed \(t_{\min}\), then also \(v_{\mathfrak p}(j-k)\ge t_{\min}+4\).

Group the four elements by their residues modulo \(\pi^{t_{\min}+4}\).
From any fixed vertex the other three fall into at most two classes,
according as the incident edge attains \(t_{\min}\) or exceeds \(t_{\min}\).
Four classes are therefore impossible. If there were three, taking a
vertex of the repeated class would give the same contradiction.
For vertices in distinct classes the valuation of their difference
is exactly \(t_{\min}\), as is seen by taking either of the remaining vertices
as the fixed vertex.

If all four are in one class, choose \(t_{ac}=t_{\min}\).
In \eqref{loc:diff} the term \(2b(1+ac)\) has valuation \(t_{\min}+2\),
whereas the other terms, including \(d-c\), have larger valuation.
If the classes have sizes three and one, take \(d\) alone. Then
\(v_{\mathfrak p}(d-c)=t_{\min}\) and the right side of \eqref{loc:diff} has valuation
greater than \(t_{\min}\).

It remains to consider classes \(\{a,b\}\) and \(\{c,d\}\).
If a cross edge attains \(t_{\min}\), take it to be \(ac\) and apply
\eqref{loc:diff} as in the one-class case. Otherwise all cross edges
have valuation at least \(t_{\min}+4\), and \(t_{ab}=t_{cd}=t_{\min}\) by the distinctness of the
two classes. We have
\[
 b\equiv a,\qquad c\equiv d\equiv-1/a\pmod{\pi^{t_{\min}+4}}.
\]
The congruence for the ratio of the two internal squares gives
\[
 v_{\mathfrak p}\bigl((1+a^2)(1-a^{-2})\bigr)\ge t_{\min}+4.
\]
Since \(v_{\mathfrak p}(1+a^2)=t_{\min}\), it follows that \(v_{\mathfrak p}(1-a^2)\ge4\), and hence
\(t_{\min}=v_{\mathfrak p}(2)=2\).

Let \(t_{ac}=L\) be minimal among the cross edges. If \(t_{bc}>L\),
then \(t_{bc}\ge L+4\), so \eqref{loc:roots} gives \(t_{ad}=L+2\),
contrary to the common residue modulo \(4\). Thus \(t_{bc}=L\).
The same root identity at \(a\) and at \(b\) now gives
\(t_{ad}=t_{bd}=L\). By \eqref{loc:clusters},
\(v_{\mathfrak p}(a-b),v_{\mathfrak p}(c-d)\ge L+4\). The last two terms on the right of
\eqref{loc:diff} have valuations \(L+2,L+3\), respectively.
This is again impossible.

\smallskip
\noindent\emph{Two local units.}
Write \(p,q\) for the local units and \(x,y\) for the other entries.
Then \(x,y\equiv0\pmod2\). For \(h=2\) this follows from
\(px=(r_{px}-1)(r_{px}+1)\), since both factors are divisible by
\(\pi\), and similarly for \(y\). Consequently \(p\equiv q\pmod2\).
The edge root satisfies \(r_{xy}^2\equiv1\pmod4\), hence \(r_{xy}\equiv1\pmod2\).
Indeed, \(v_{\mathfrak p}(r_{xy}-1)<h\) would give \(v_{\mathfrak p}(r_{xy}+1)=v_{\mathfrak p}(r_{xy}-1)\) and
\(v_{\mathfrak p}(r_{xy}^2-1)<2h\). By \eqref{loc:valuation} on \(xy\),
\[
 v_{\mathfrak p}(F)=hk_{xy},\qquad k_{xy}=\ell,\qquad F/2^\ell\equiv1\pmod2.
\]
If the common residue of \(p,q\) modulo \(\pi\) differed from \(1\),
the residue field would be \(\mathbb F_4\), with
\(r_{pq}\equiv1+p\not\equiv0,1\pmod2\). Applying
\eqref{loc:valuation} on \(pq\) would give \(k_{pq}=\ell\) and
\(r_{pq}\equiv1\pmod2\), a contradiction. Thus \(v_{\mathfrak p}(r_{pq})>0\).
The same formula gives \(k_{pq}<\ell\) and
\(r_{pq}/2^{\ell-k_{pq}}\equiv1\pmod2\).
In particular \(r_{pq}\equiv0\) or \(2\pmod4\), and \(pq\equiv-1\pmod4\).

Choose \(p\) to be a nonunit of \(\OK\). By \eqref{loc:U} modulo
\(\pi\), the indices on \(px,py\) have the same parity. Suppose
\(h=2\) and \(p\equiv q\equiv1+\pi\pmod2\). If the indices are odd,
then \eqref{loc:F} modulo \(2\) gives
\(0\equiv r_{px}+p\equiv r_{py}+p\), since both squares
are \(1\) modulo \(2\). Thus \(v_{\mathfrak p}(x)=v_{\mathfrak p}(y)=2\). Now
\(v_{\mathfrak p}(r_{xy}^2-1)=4\) and \(v_{\mathfrak p}(r_{xy}-1),v_{\mathfrak p}(r_{xy}+1)\ge2\), forcing equality in both.
This is impossible, since two elements of valuation \(2\) over the
residue field \(\mathbb F_2\) have difference of valuation at least
\(3\), whereas their difference here is \(2\).
If the indices are even, \eqref{loc:valuation} gives
\(r_{px}\equiv r_{py}\equiv1\pmod2\), so \(x,y\equiv0\pmod4\).
Equation \eqref{loc:reg} then gives
$q\equiv p+2\pmod4$, because $x,y\equiv0\pmod4$ and
the product of the three roots is $1$ modulo $2$.
Together with $pq\equiv-1\pmod4$ this yields
\[
 (p+1)^2=p^2+2p+1\equiv0\pmod4.
\]
Yet $p\equiv1+\pi\pmod2$ and $v_{\mathfrak p}(2)=2$ imply
$v_{\mathfrak p}(p+1)=1$; hence $v_{\mathfrak p}((p+1)^2)=2<v_{\mathfrak p}(4)=4$.
This contradiction excludes the remaining ramified subcase.

Hence \(p\equiv q\equiv1\pmod2\) in all cases. On any cross edge
an odd index gives \(\varrho\equiv1\pmod2\) by \eqref{loc:F}, and an even
index gives the same conclusion by \eqref{loc:valuation}. Squaring
yields \(x,y\equiv0\pmod4\).

\smallskip
\noindent\emph{No local units.}
Every \(r_{ij}\) is a local unit and \(i+j\equiv0\pmod\pi\).
The expression for \(F/(m\varrho)\) gives \(v_{\mathfrak p}(F)=hk_{ij}\), so all
\(k_{ij}=\ell\). Only the ramified case requires further work.
Write \(i\equiv\pi\alpha_i\pmod2\) with \(\alpha_i\in\{0,1\}\).
Comparing squares modulo \(\pi^3\) gives
\(r_{ij}\equiv1+\pi\alpha_i\alpha_j\pmod2\).
Let \(\iota=1\) if \(\ell=0\) and \(\iota=0\) otherwise.
Equation \eqref{loc:F} modulo \(2\), after division by \(2^\ell\),
shows that
\[
 \alpha_i\alpha_j+\iota(\alpha_i+\alpha_j)
\]
is constant in \(\mathbb F_2\) on all edges. The sum of the four
\(\alpha_i\) is even. Two ones are impossible by comparing the two
edges with equal endpoint residues. If all four are one, all six roots
are congruent modulo \(2\). Subtracting squares at any common vertex
then gives \(v_{\mathfrak p}(i-j)\ge3\) for all distinct \(i,j\).
In \eqref{loc:diff} only the final term has valuation \(2\), a
contradiction. Thus all four \(\alpha_i\) vanish.
\end{proof}

\subsection{Combining the local conditions}

If \(2\) splits, the two primes must give the same number of local units.
Indeed, one case in Lemma~\ref{loc:units} has all six \(k_{ij}\) equal
and the other has \(k_{pq}<\ell\). When there are two local units,
their labels must agree at the two primes. Complementary label sets
would give both \(k_{pq}<\ell\) and \(k_{pq}=\ell\). Suppose instead
that the sets are \(\{p,q\}\) and \(\{p,x\}\), with remaining vertex
\(y\). Then \(q\) is a nonunit of \(\OK\). At the second prime
\(k_{qy}=\ell>0\). Thus \(U_q\equiv1\) at the first prime, and the
edge \(pq\), whose root vanishes in the first residue field, must
have an even index by \eqref{loc:U}. At the second prime \(pq\) is
a cross edge with even index, giving \(k_{pq}=\ell\), a contradiction.

We can therefore work with congruences in \(\OK\) modulo powers of
\(2\), or equivalently in \(\mathcal R=\OK\otimes_{\Z}\Z_2\).
We next use regularity to gain one more power of \(2\).

\begin{lemma}\label{loc:patterns}
After relabelling, one of the following alternatives holds.
\begin{enumerate}
\item All entries are even. Exactly one is \(2\) modulo \(4\), and
the others are \(0\) modulo \(4\). Every \(r_{ij}\) is \(\pm1\)
modulo \(4\), and every \(k_{ij}=\ell\).
\item The entries are \(p,q,x,y\) as in
\eqref{loc:mixed1}--\eqref{loc:mixed2}, with
\(p\equiv\pm1,\ q\equiv-p\pmod4\) and \(x,y\equiv0\pmod8\).
All roots except \(r_{pq}\) are \(\pm1\) modulo \(4\).
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that all entries are even. Put \(t_i=i/2\) and
\(V_{ij}=(r_{ij}-1)/2\), which is integral since \(r_{ij}^2\equiv1\pmod4\).
Then \(V_{ij}^2+V_{ij}=t_i t_j\). By \eqref{loc:reg},
\(\sum_i t_i\equiv1\pmod2\). Put \(\iota=1\) if \(\ell=0\), and \(\iota=0\) otherwise. For \(W=(F/2^\ell-1)/2\), which belongs to \(\mathcal R\),
equations \eqref{loc:G} and \eqref{loc:F} give
\begin{equation}\label{loc:W}
 W\equiv V_{ij}+\iota(t_i+t_j)+\epsilon_{ij}\pmod2,
 \qquad \epsilon_{ij}\in\mathbb F_2 .
\end{equation}
Here \(\epsilon_{ij}\) is the residue of \((m_{ij}/2^\ell-1)/2\).
The root formula \eqref{loc:roots} similarly yields
\(V_{ad}\equiv V_{ab}+V_{ac}+t_a+\epsilon\pmod2\)
for some \(\epsilon\in\mathbb F_2\). Substituting \eqref{loc:W} and
using the sum of the \(t_i\) gives \(W+t_a\in\mathbb F_2\) modulo \(2\).
This holds for every \(a\). Hence the residues of the four \(t_i\)
are \(\eta,\eta,\eta,\eta+1\) in some order, since their sum is \(1\).
Now \eqref{loc:W} shows that all \(V_{ij}\) differ by elements of
\(\mathbb F_2\) modulo \(2\). All products \(t_i t_j\) are therefore
equal modulo \(2\), so \(\eta^2=\eta(\eta+1)\) and \(\eta=0\).
It follows from \eqref{loc:W} that each \(V_{ij}\) lies in
\(\mathbb F_2\) modulo \(2\), proving the first assertion.

In the second case choose \(p\) to be a nonunit of
\(\OK\). For \(xy\) and all cross edges, \(\varrho^2\equiv1\pmod4\), so
\(G_m(\varrho^2)\equiv1\pmod4\). The edge \(xy\) gives
\(F/2^\ell\equiv\pm r_{xy}\pmod4\). On \(px\) an even index has
\(k_{px}=\ell\), and \eqref{loc:F} divided by \(2^\ell\) gives
\(F/2^\ell\equiv\pm r_{px}\pmod4\). Indeed, the second term is zero
modulo \(4\) if \(\ell\ge2\), and is \(2\) modulo \(4\) if \(\ell=1\),
which changes the sign since \(r_{px}\equiv1\pmod2\).
For an odd index, the stronger congruence
\eqref{loc:valuation} need not apply to a cross edge.
We instead use \eqref{loc:F} directly: $F\equiv m r_{px}+p\pmod4$
and $F\equiv0$ or $2\pmod4$, so
$r_{px}\equiv\pm p\pmod4$.
The same rules hold for all cross edges.

By \eqref{loc:U}, the indices on \(px,py\) have the same parity.
Thus \(r_{px}r_{py}\equiv\pm1\pmod4\). Since
\(r_{pq}=\pm r_{px}r_{py}\pm p r_{xy}\) is \(0\) or \(2\) modulo \(4\),
we obtain \(p\equiv\pm r_{xy}\pmod4\) and \(q\equiv-p\pmod4\).
All cross roots are now \(\pm r_{xy}\) modulo \(4\).
The identity \(r_{xp}=\pm r_{xq}r_{xy}\pm x r_{qy}\) implies
\(r_{xy}\equiv\pm1\pmod4\). Squaring the cross roots gives
\(x,y\equiv0\pmod8\).
\end{proof}

\subsection{Comparison with the conjugate recurrences}

\begin{proof}[Proof of Proposition~\ref{prop:zero}]
Take an integral basis \(1,\tau\) of \(\OK\). For \(z\in\mathcal R\)
let
\[
 [z]=\frac{z-\bar z}{\tau-\bar\tau}\in\Z_2 .
\]
This is the coefficient of \(\tau\), so the operation is integral even
at a ramified prime. We use \([zw]=z[w]+\bar w[z]\) and
\([z^2]=\operatorname{Tr}(z)[z]\), where
\(\operatorname{Tr}(z)=z+\bar z\).

Assume that some entry is nonreal, and put
\[
 \beta=\min_{i\in\mathcal A}v_2([i]),\qquad
 B_i=\left(\frac{[i]}{2^\beta}\bmod 2\right)\in\mathbb F_2 .
\]
Here \(v_2(0)=+\infty\), and at least one \(B_i\) is nonzero.
For a polynomial \(L\) with coefficients in \(\Z_{(2)}\) let
\(D_L(X,Y)\) be the polynomial \((L(X)-L(Y))/(X-Y)\).
Then \([L(\varrho)]=[\varrho]D_L(\varrho,\bar \varrho)\). By Lemma~\ref{loc:patterns}
each \(\varrho\) is \(0\) or \(1\) modulo \(2\). Hence by \eqref{loc:G}
\[
 H=D_{R_{2m}}(\varrho,\bar \varrho)\equiv1,\qquad
 J=D_{R_m^2}(\varrho,\bar \varrho)\equiv \varrho+\bar \varrho\equiv0\pmod2 .
\]
Taking the coefficient of \(\tau\) in \eqref{loc:F} gives the exact
identity
\begin{equation}\label{loc:coeff}
 [F/m]=[\varrho]\bigl(H+m(i+j)J\bigr)
          +m\overline{R_m(\varrho)^2}[i+j]
\end{equation}
on the edge \(ij\). The coefficient of \([\varrho]\) is a unit of \(\mathcal R\).

Suppose first that all four entries are even. Since
\(r_{ij}\equiv\pm1\pmod4\), the integer
\(\operatorname{Tr}(r_{ij})/2\) is odd. Using
\(\operatorname{Tr}(r_{ij})[r_{ij}]=[ij]\), writing
\(t_i=i/2\), and applying
\([zw]=z[w]+\bar w[z]\), we first obtain the exact reduction
\[
 S_{ij}=\frac{[r_{ij}]}{2^\beta}
 \equiv t_iB_j+\overline{t_j}B_i\pmod2.
\]
Indeed $\operatorname{Tr}(r_{ij})/2$ is an odd integer,
so division by this factor does not affect reduction modulo $2$.
By the first alternative of Lemma~\ref{loc:patterns}, each
$t_j\equiv0$ or $1\pmod2$, and hence
$\overline{t_j}\equiv t_j\pmod2$. Therefore
\begin{equation}\label{loc:S-even}
 S_{ij}\equiv t_iB_j+t_jB_i\pmod2.
\end{equation}
Because \(k_{ij}=\ell\) on every edge, \eqref{loc:coeff} gives
\[
 W_0=\frac{[F]}{2^{\beta+\ell}}
 \equiv S_{ij}+\iota(B_i+B_j)\pmod2 ,
\]
where \(\iota=1\) for \(\ell=0\) and \(\iota=0\) otherwise.
Applying the same coefficient operation to \eqref{loc:roots} and
dividing by \(2^\beta\) gives
\[
 S_{ad}\equiv S_{ab}+S_{ac}+B_a\pmod2 .
\]
Consequently \(W_0\equiv B_a+\iota\sum_i B_i\pmod2\) for every \(a\).
All \(B_i\) are equal. Two entries divisible by \(4\) give \(S_{ij}=0\)
modulo \(2\) and hence \(W_0\equiv0\pmod2\). This forces every
\(B_i=0\), a contradiction.

Now take the second alternative of Lemma~\ref{loc:patterns}. As
\(x,y\equiv0\pmod8\), we have \(2^{\beta+3}\mid[xy]\) and therefore
\(2^{\beta+2}\mid[r_{xy}]\). On $xy$, equation \eqref{loc:coeff} with
$k_{xy}=\ell\ge1$ gives
$2^{\beta+\ell+1}\mid[F]$: the first term on the right
of \eqref{loc:coeff}, after multiplication by $m$, is divisible
by $2^{\beta+\ell+2}$, whereas the second is divisible by
$2^{\beta+2\ell}$. Both are multiples of
$2^{\beta+\ell+1}$ since $\ell\ge1$.
Consequently $2^{\beta+1}\mid[F/m_{ij}]$ on every edge.
Since the coefficient of $[\varrho]$ in \eqref{loc:coeff} is a unit,
and $2^\beta\mid[i+j]$, we deduce $2^\beta\mid[r_{ij}]$.
Reducing \eqref{loc:coeff} after division by $2^\beta$ gives
\begin{equation}\label{loc:S-mixed}
 S_{ij}\equiv (m_{ij}\bmod2)\,
 \overline{R_{m_{ij}}(r_{ij})^2}(B_i+B_j)
 \equiv (m_{ij}\bmod2)\,r_{ij}^2(B_i+B_j)
 \pmod2,
\end{equation}
where the second congruence uses \eqref{loc:G} and the fact
that the roots are $0$ or $1$ modulo $2$.
On the edge $pq$ the root $r_{pq}$ is even, and on $xy$ the
index $m_{xy}$ is even. Therefore
\[
 S_{pq}\equiv S_{xy}\equiv0\pmod2.
\]
In fact $r_{pq}\equiv0\pmod2$ and $[r_{pq}]\equiv0\pmod{2^{\beta+1}}$.
The identity
$[pq]=\operatorname{Tr}(r_{pq})[r_{pq}]$ then gives
$2^{\beta+2}\mid[pq]$, since $2\mid\operatorname{Tr}(r_{pq})$.
As $p\equiv q\equiv1\pmod2$, the product identity
$[pq]=p[q]+\bar q[p]$ yields
\begin{equation}\label{loc:Bpq}
 B_p=B_q\quad\text{in }\mathbb F_2.
\end{equation}
On a cross edge $r_{px}\equiv1\pmod2$, so
$S_{px}\equiv m_{px}(B_p+B_x)\pmod2$, and similarly for the
other cross edges.
On the edge $px$, the identity
$\operatorname{Tr}(r_{px})[r_{px}]=[px]$ gives
$0\equiv pB_x+\bar x B_p\equiv B_x\pmod2$.
Similarly $B_y=0$.  At least one of $p,q$ is a nonunit of $\OK$;
interchanging these labels if necessary, take $p$ to be a nonunit.
The two congruences on $px,py$ now read
\[
 S_{px}\equiv m_{px}B_p,\qquad
 S_{py}\equiv m_{py}B_p\pmod2.
\]
Equation~\eqref{loc:U} at the common endpoint $p$ shows that
$m_{px}$ and $m_{py}$ have the same parity.  Hence
$S_{px}=S_{py}$.  The regular-root identity
$r_{pq}=\pm r_{px}r_{py}\pm p r_{xy}$ gives
\[
 0\equiv S_{pq}\equiv S_{px}+S_{py}+B_p=B_p\pmod2.
\]
Now \eqref{loc:Bpq} implies $B_q=0$. Together with
$B_x=B_y=0$ this contradicts the definition of $\beta$.

Thus \(a,b,c,d\) are rational integers. A same-sign pair has real
root \(\varrho\), and \eqref{loc:F} shows that \(e\) is real and hence a
rational integer. For an opposite-sign pair we would have \(pq<-1\)
since zero roots are excluded. Its root \(\varrho\) is purely imaginary.
Then \(P_{2m}(\varrho)\) is real and \(Q_{2m}(\varrho)\) is purely imaginary.
The latter is nonzero since \(e\ne0\), and the former cannot vanish
since \(-pqQ_{2m}(\varrho)^2=1\) is impossible for \(|pq|\ge2\).
The formula for \(e\) preceding \eqref{loc:F} would give a nonzero
imaginary part. Hence all four entries have the same sign.
The roots in \eqref{loc:pair} are now real, so \(e\) has that sign
as well, since some entry has absolute value greater than \(1\).
Simultaneously negate all five entries if necessary, so that they
are positive integers; this does not change any pairwise product.
For any distinct two of them, $xy+1$ is a positive rational integer
and a square in $\OK$.  By Lemma~\ref{lem:rational-square}
it is a square in $\Z$.  We obtain a positive integer
Diophantine quintuple, contrary to Theorem~\ref{thm:classical-plus}.
\end{proof}

\section{The exceptional Gaussian case}\label{sec:gauss}

It remains to consider the case $K=\Q(\sqrt{-1})$ and $f=a=\sqrt{-1}$. The initial
root at $\sqrt{-1}$ is zero, so the even-index formulas used in the previous
section must be replaced by formulas adapted to this initial value.

\begin{proposition}\label{prop:gauss}
There is no Diophantine quintuple $\{\sqrt{-1},b,c,d,e\}$ in $\Z[\sqrt{-1}]$ with
$\{\sqrt{-1},b,c,d\}$ regular, all pairwise products different from $-1$,
and the following property. For each pair $p,q$ in $\{\sqrt{-1},b,c,d\}$ one can write
\[
 \binom{X_p}{X_q}
 =
 M_{pq}(r_{pq})^{n_{pq}}
 \binom{r_p}{r_q},
 \qquad r_{pq}^2=1+pq,
\]
where $r_j^2=1+\sqrt{-1}j$ and $X_j^2=1+je$ for $j=p,q$. The integer $n_{pq}$
is even except possibly for $\{p,q\}=\{\sqrt{-1},-3\sqrt{-1}\}$.
The signs of the roots may depend on the pair.
\end{proposition}

\begin{proof}
Choose $r_b,r_c,r_d\in\Z[\sqrt{-1}]$ independently, and write
\[
 R_b=r_b^2=1+\sqrt{-1}b,\qquad R_c=r_c^2=1+\sqrt{-1}c,\qquad R_d=r_d^2=1+\sqrt{-1}d.
\]
We choose signs so that
\begin{equation}\label{gau:markov}
 R_b+R_c+R_d=2r_b r_c r_d.
\end{equation}
Indeed, regularity gives $r_d=r_b r_c\pm \sqrt{-1}\sqrt{1+bc}$ after a choice of sign
for $r_d$. Squaring $r_d-r_b r_c$ and using $1+bc=R_b+R_c-R_b R_c$ gives
\eqref{gau:markov}. All three roots are nonzero.

\smallskip
\noindent\emph{The pairs containing $\sqrt{-1}$.}
Fix one square root $X$ of $1+\sqrt{-1}e$ and put $u=X/(2\sqrt{-1})$. Then
\[
 e=\sqrt{-1}(1+4u^2).
\]
On the pair $\sqrt{-1},b$ the initial vector has entries $0,\pm r_b$.
The formula for a matrix power therefore gives $X=\pm \sqrt{-1} r_b Q_{n_{\sqrt{-1},b}}(r_b)$,
where the sign absorbs any change of the chosen square root.
The exponent cannot be zero since $e\ne \sqrt{-1}$.
For $n_{\sqrt{-1},b}=2m$ we obtain
\begin{equation}\label{gau:single}
 u=\pm m\Phi_m(R_b),\qquad \Phi_m(Y)=YG_m(Y).
\end{equation}
Here $Q_{2m}(-r_b)=-Q_{2m}(r_b)$, so our choice of $r_b$ in
\eqref{gau:markov} entails no restriction.
The corresponding formulas for $R_c$ and $R_d$ have their own indices.
At least two of the exponents $n_{\sqrt{-1},b}$, $n_{\sqrt{-1},c}$
and $n_{\sqrt{-1},d}$ are even. In particular
$u\in\Z[\sqrt{-1}]$ by $Q_{2m}(Y)=2P_m(Y)Q_m(Y)$ for any one
of the pairs with even exponent.

Let $v_G$ be the valuation at $1+\sqrt{-1}$, normalized by
$v_G(2)=1$, so $v_G(1+\sqrt{-1})=1/2$.  Put $v_G(0)=+\infty$.
Conjugation preserves this valuation.
The following explicit expansion makes the required local estimates
independent of any assumption on the parity of the index.  For $m>0$,
\begin{equation}\label{gau:explicitG}
 G_m(Y)=1+\sum_{k=1}^{m-1}
 \frac{2^k}{k!(2k+1)!!}
 \left(\prod_{j=1}^{k}(m^2-j^2)\right)(Y-1)^k .
\end{equation}
For completeness, this follows from $G_m(1)=1$ and the differential
equation
\[
 Y(1-Y)G_m''+(\tfrac32-3Y)G_m'+(m^2-1)G_m=0,
\]
whose Taylor coefficients at $Y=1$ satisfy
\[
 \beta_{k+1}=\frac{2(m^2-(k+1)^2)}{(k+1)(2k+3)}\beta_k,
 \qquad \beta_0=1.
\]
The recurrence terminates at $k=m-1$ and gives
\eqref{gau:explicitG}.  For $m<0$, use $Q_{-m}=-Q_m$, so
$G_{-m}=G_m$.  Every $k\ge1$ has
$v_2(2^k/k!)=k-v_2(k!)\ge1$, and $(2k+1)!!$ is odd.  Consequently
\[
 G_m(Y)\in1+2(Y-1)\Z_{(2)}[Y],\qquad
 \Phi_m(Y)=Y+2Y(Y-1)H_m(Y)
\]
for some $H_m\in\Z_{(2)}[Y]$.  Taking differences now gives,
for Gaussian integers $Y,Z$,
\begin{align}
 v_G(G_m(Y))&=0,\qquad
 v_G(G_m(Y)-G_m(Z))\ge 1+v_G(Y-Z), \label{gau:g}\\
 v_G(\Phi_m(Y)-\Phi_m(Z))&=v_G(Y-Z). \label{gau:phi}
\end{align}
Indeed, the divided difference of $\Phi_m$ is congruent to $1$
modulo $2$. Taking $Z=\overline Y$ shows that whenever $u$ is real,
every $Y$ occurring in an even-index formula \eqref{gau:single} is real.

Suppose an odd exponent occurs. Relabel so that $b=-3\sqrt{-1}$.
Then $r_b=\pm2$, and $u=\pm Q_{n_{\sqrt{-1},b}}(2)$ is an odd rational integer by
the recurrence for $Q_{n_{\sqrt{-1},b}}$. Thus $R_c$ is real and $v_G(R_c)=0$ by
\eqref{gau:single} and \eqref{gau:g}. Since $R_c$ is a Gaussian square,
$R_c=\pm k^2$ for some odd positive integer $k$.
But $1+bc=4-3R_c$ must be a Gaussian square. For $R_c=-k^2$ this
positive integer is $7$ modulo $8$. For $R_c=k^2$ the case $k=1$
gives $c=0$, and otherwise $4-3k^2$ is negative and $1$ modulo $8$.
Neither possibility gives a square in $\Z[\sqrt{-1}]$.
We may henceforth use \eqref{gau:single} for all three entries.

\smallskip
\noindent\emph{Comparison with the conjugate equations.}
We prove that $u$ is real. For $x\in\Q(\sqrt{-1})^\times$ write
$\chi(x)=x/\overline x$. Every such quotient is a local unit and
has residue $1$ in $\mathbb F_2$. Suppose $u\ne\overline u$, and set
\[
 \theta=\chi(u),\qquad w=v_G(\theta-1).
\]
Then $0<w<\infty$. For each $Y\in\{R_b,R_c,R_d\}$, with the corresponding
$m$ in \eqref{gau:single}, we have
\[
 v_G(u)=v_G(m)+v_G(Y),\qquad
 w=v_G(Y-\overline Y)-v_G(Y)
\]
by \eqref{gau:g} and \eqref{gau:phi}. Thus
$v_G(\chi(G_m(Y))-1)\ge 1+w+v_G(Y)>w$.
Since $\chi(u)=\chi(Y)\chi(G_m(Y))$, it follows that
\begin{equation}\label{gau:approx}
 v_G(\chi(Y)-\theta)>w\qquad(Y=R_b,R_c,R_d).
\end{equation}

The right side of \eqref{gau:markov} has valuation
$1+(v_G(R_b)+v_G(R_c)+v_G(R_d))/2$, strictly greater than the least of the
three valuations. A unique minimum would give the same minimum
on the left. If all three were equal, division of the sum by $R_b$ would give
residue $1+1+1=1$, again impossible. Thus the minimum occurs
exactly twice. Relabelling, we may assume that
\[
 v_G(R_b)=v_G(R_c)=\alpha<\gamma=v_G(R_d).
\]
We now use the pair $b,d$. Define
\[
 V=r_{bd}^2=1+bd=R_b+R_d-R_b R_d,\qquad L=R_b+R_d-2R_b R_d.
\]
Both $V$ and $L$ have valuation $\alpha$, and
\begin{equation}\label{gau:crossapprox}
 v_G(\chi(V)-\theta)>w,\qquad v_G(\chi(L)-\theta)>w.
\end{equation}
In fact $R_b-\theta\overline R_b$ and $R_d-\theta\overline R_d$ have
valuation greater than $\alpha+w$ by \eqref{gau:approx}.
The product $\chi(R_b R_d)$ differs from $\theta^2$ by an element of
valuation greater than $w$. Hence
\[
 v_G(R_b R_d-\theta\overline{R_b R_d})=\alpha+\gamma+w>\alpha+w.
\]
This proves \eqref{gau:crossapprox}. In particular
$v_G(V-\overline V)=\alpha+w$, whence
\begin{equation}\label{gau:crossg}
 v_G(\chi(G_j(V))-1)>w\qquad(j\ne0)
\end{equation}
by \eqref{gau:g}.

Let $2n$ be the exponent for the pair $b,d$. Once again $n\ne0$.
Squaring the first coordinate
$\pm r_b P_{2n}(r_{bd})\pm b r_d Q_{2n}(r_{bd})$, subtracting $R_b$, and dividing
by $b$ gives
\[
 e-\sqrt{-1}=(d R_b+b R_d)Q_{2n}(r_{bd})^2\pm r_b r_d Q_{4n}(r_{bd}).
\]
Here we used $P_{2n}(r_{bd})^2-1=bdQ_{2n}(r_{bd})^2$.
Since $d R_b+b R_d=\sqrt{-1}L$, division by $4\sqrt{-1}$ gives
\begin{equation}\label{gau:cross}
 u^2=U_1+U_2,\qquad
 U_1=\pm nH G_{2n}(V),\qquad
 U_2=n^2LVG_n(V)^2,
\end{equation}
where $H=-\sqrt{-1} r_b r_d r_{bd}$.  Changing the sign of any of $r_b,r_d,r_{bd}$
changes $H$ only by a sign; hence the quotient
$\chi(H)=H/\overline H$ used below is independent of these
sign choices.  The two terms have different behaviour under
conjugation.
Put $\zeta=\chi(H)$. Since $H^2=-R_b R_d V$, equations
\eqref{gau:approx} and \eqref{gau:crossapprox} give
$v_G(\zeta^2-\theta^3)>w$. Consequently
\[
 v_G(\zeta^2-\theta^4)=w.
\]
Both $\zeta-\theta^2$ and $\zeta+\theta^2$ have positive valuation,
so $0<v_G(\zeta-\theta^2)<w$. By \eqref{gau:crossapprox}
and \eqref{gau:crossg},
\[
 v_G(\chi(U_1)-\theta^2)<w,\qquad
 v_G(\chi(U_2)-\theta^2)>w.
\]
Subtracting $\theta^2$ times the conjugate of \eqref{gau:cross}
from \eqref{gau:cross} gives
\[
 \overline{U_1}\bigl(\chi(U_1)-\theta^2\bigr)
 =-\overline{U_2}\bigl(\chi(U_2)-\theta^2\bigr).
\]
Thus $v_G(U_1)>v_G(U_2)$. Writing $j=v_G(n)$, we deduce
\[
 j+\alpha+\gamma/2>2j+2\alpha=2v_G(u).
\]
It follows that $\gamma>2v_G(u)$, whereas the formula
\eqref{gau:single} for $R_d$ gives $v_G(u)\ge\gamma$. This contradiction
proves that $u$ is real.

\smallskip
\noindent\emph{Reduction to positive integers.}
Now $u\in\Z$ and $R_b,R_c,R_d\in\Z$ by \eqref{gau:phi}.
Each of $r_b,r_c,r_d$ is either real or purely imaginary. Their product
is real and nonzero by \eqref{gau:markov}.
They cannot all be rational integers. Otherwise let $2^h$ be
the largest power of $2$ dividing all three. After division by
$2^{2h}$ the equation takes the form
\[
 x^2+y^2+z^2=2^{h+1}xyz
\]
with at least one of $x,y,z$ odd. Reduction modulo $2$ forces
exactly two to be odd. The two sides are then $2$ and $0$
modulo $4$, respectively.

Exactly two of $r_b,r_c,r_d$ are therefore purely imaginary, say
$r_b=\sqrt{-1}k$ and $r_c=\sqrt{-1}l$ with $k,l\in\Z\setminus\{0\}$.
The four distinct entries $\sqrt{-1},b,c,e$ are $\sqrt{-1}$ times the positive
integers
\[
 1,\qquad 1+k^2,\qquad 1+l^2,\qquad 1+4u^2.
\]
For any two distinct members $x,y$ of this list, $1-xy$ is a
negative rational integer and a Gaussian square. By Lemma~\ref{lem:rational-square} with $\kappa=1$, this implies
that $xy-1$ is a square in $\Z$.  The four positive integers
would form a $D(-1)$-quadruple, contrary to
Theorem~\ref{thm:classical-minus}.
\end{proof}

\section{The case of \texorpdfstring{$D(1)$}{D(1)}}\label{sec:positive}

\begin{proof}[Proof of Theorem~\ref{thm:second}]
Suppose a regular quadruple extends to a quintuple.
Order the five entries by modulus. Proposition~\ref{prop:top}
shows that the regular quadruple must be $\mathcal A=\{a,b,c,d\}$.
Lemma~\ref{lem:nounits} excludes zero roots and gives $D\ge6$.
Lemma~\ref{lem:common} now supplies a common initial parameter $f$.
If $f=0$, Lemma~\ref{lem:zeroedges} gives the six representations
excluded by Proposition~\ref{prop:zero}. In the remaining case we
may assume $K=\Q(\sqrt{-1})$ and $a=f=\sqrt{-1}$. Lemma~\ref{lem:gaussedges}
gives exactly the hypotheses of Proposition~\ref{prop:gauss}.
This is again impossible.
\end{proof}

\begin{theorem}\label{thm:plus}
There is no $D(1)$-quintuple in the ring of integers of an imaginary
quadratic field.
\end{theorem}
\begin{proof}
Suppose that a Diophantine quintuple exists in $\OK$.
By Theorem~\ref{thm:first}, its first four entries in order of modulus
form a regular quadruple, contrary to Theorem~\ref{thm:second}.
\end{proof}

\section{The case of \texorpdfstring{$D(-1)$}{D(-1)}}\label{sec:negative}

We use the preceding gap and approximation arguments for the negative
sign, recording the algebraic changes and giving the additional
arguments explicitly. The ordering is as in \eqref{eq:order}.

\begin{lemma}\label{lem:minus-regular}
Multiplication by $\sqrt{-1}$ gives a bijection between $D(-1)$-tuples and
$D(1)$-tuples in $\Z[\sqrt{-1}]$, preserving their cardinality and moduli.
If $K\ne\Q(\sqrt{-1})$, no $D(-1)$-quadruple in $\OK$ satisfies
\begin{equation}\label{minus:regular}
 (a+b-c-d)^2=-4(ab-1)(cd-1).
\end{equation}
\end{lemma}
\begin{proof}
The first assertion follows from $(\sqrt{-1}a)(\sqrt{-1}b)+1=-(ab-1)$.
For the second, put $r^2=ab-1$, $s^2=ac-1$ and $t^2=bc-1$.
By \eqref{eq:regular} and \eqref{eq:symmetric}, a solution of
\eqref{minus:regular} has the form $d=a+b+c-2abc\pm2rst$ and satisfies
$ad-1=-(at\mp rs)^2$, with analogous identities for $bd-1$ and $cd-1$.
If $d$ is an actual extension, all three quantities are squares.
Since $-1$ is not a square in $K$, they must vanish. This gives
$ad=bd=cd=1$, contrary to the distinctness of $a,b,c$.
\end{proof}

For the following estimates and finite enumeration suppose
$K\ne\Q(\sqrt{-1})$. Thus every $D(-1)$-quadruple is irregular, and the formal
values in \eqref{eq:regular} need not be actual extensions.

\begin{lemma}\label{lem:minus-weak}
Let $\{a,b,c,d\}$ be a $D(-1)$-quadruple. If $C\ge25$, then
\[
 D>(3.01)^2 A^2C^3,\qquad |\sqrt{cd-1}|>3AC^2.
\]
\end{lemma}
\begin{proof}
Use the permutation $i,j,k$, the parameter $h=\sqrt{D/C}$ and the
branches of the square roots in Lemma~\ref{lem:weak}. If $h\le3.01AC$,
set $z=\sqrt{kd-1}$ and $\eta_x=\sqrt{(xk-1)(xd-1)}-xz$ for $x=i,j$.
Both $\eta_x$ belong to $\OK$. In the square-root remainder formula, replace
$1/(xk),1/(xd),1/(kd)$ by their negatives. The bounds on the remainders
are identical, and the linear terms still cancel. The same convexity
estimate therefore gives $|\eta_i-\eta_j|<1$, so $\eta_i=\eta_j=\eta$.
Squaring gives
\[
 2z\eta=x-k-d+(1-\eta^2)/x\qquad(x=i,j).
\]
Subtracting yields $\eta^2=1-ij$, and then $2z\eta=i+j-k-d$,
contrary to Lemma~\ref{lem:minus-regular}. The bound for the root
follows from $|cd-1|\ge CD-1$.
\end{proof}

\begin{lemma}\label{lem:minus-strong}
Let $\{a,b,c,d\}$ be a $D(-1)$-quadruple with $B\ge100$. Then
\[
 D\ge60B^3C^3.
\]
\end{lemma}
\begin{proof}
Suppose otherwise. With $z^2=cd-1$, $Z=|z|$, $X=Z/C^2$ and
$H=X/\sqrt B$, Lemma~\ref{lem:minus-weak} gives \eqref{gap:range}.
Use the backward steps of Section~\ref{sec:gap} with
$r_{pc}^2=pc-1$, $y_p^2=pd-1$, $\nu_{pc}^2=pc$, and the same branch
choices. Thus, for $p=a,b$,
\[
 M_p=\begin{pmatrix}r_{pc}&c\\p&r_{pc}\end{pmatrix},\qquad
 \binom{w_j(p)}{v_j(p)}=M_p^{-j}\binom{z}{y_p}.
\]
Here $\det M_p=-1$. With $g_0=d$ and $\delta_j=(-1)^{j+1}$,
the backward recurrence becomes
\begin{equation}\label{minus:steps}
 \begin{gathered}
 w_j^2=cg_j+\delta_j,\qquad v_j^2=pg_j+\delta_j,\\
 g_{j+1}=(2pc-1)g_j+\delta_j(p+c)-2r_{pc}w_jv_j,\\
 w_{2j}(p)\equiv(-1)^jz\pmod{2c}.
 \end{gathered}
\end{equation}
In \eqref{gap:V}, the expression for $V_j$ and the definition of
$\lambda_j$ are unchanged, while $V_jV'_j=\delta_j(1-c/p)$.
The two ratios used to bound $\lambda_j$ now have squares
$1-1/(pc)$ and $1-(c/p-1)/z^2$. The proofs of
\eqref{gap:lambda} and \eqref{gap:long} therefore give the same bounds;
in the latter, $1/(cg_j),1/(pg_j)$ are simply multiplied by $\delta_j$.
The second summands of \eqref{gap:w2} and \eqref{gap:w4} change sign,
so \eqref{gap:b2} and \eqref{gap:a4} remain valid.

For $H\le4.2$, the congruence in \eqref{minus:steps} permits comparison
of $-w_2(b)$ and $w_4(a)$. The proof of Lemma~\ref{gap:compare},
including \eqref{gap:compareineq} (which uses only the moduli of the
summands), gives $A=1$, $H>3.5$ and
\begin{equation}\label{minus:compare}
 -w_2(b)=w_4(a)=w,\qquad 0.85C/\sqrt B<|w|<1.07C/\sqrt B.
\end{equation}
If $g_3(b)\ne0$, the estimates preceding the unit argument in
Lemma~\ref{gap:zero} give $H<4.2$, $B/C>0.492H-1>0.722$ and
$|g|<1.12$, where $g=(w^2+1)/c$ is the common parameter in
\eqref{minus:compare}. Since $-1$ is not a square, $g\ne0$;
thus $g$ and $a$ are units. If $g\ne a$, then $\{a,g,b,c\}$ is a
$D(-1)$-quadruple, and Lemma~\ref{lem:minus-weak} gives $C>9B^3$,
contrary to $C<B/0.722$. Hence $g=a$. Now $v_4(a)^2=a^2-1$;
the factors $v_4(a)\pm a$ are units, and the parallelogram identity
gives $v_4(a)=0$. Applying $M_a^4$ to $(w,0)^{\mathsf T}$ yields
\[
 Z=|w|\,|1-8ac+8a^2c^2|>6C^{5/2},
\]
contrary to $X\le4.2\sqrt B$. We conclude that $g_3(b)=0$.

By \eqref{minus:steps}, both third-step coordinates are signs.
Applying $M_b^3$ and choosing a root $t$ of $t^2=bc-1$ and the common
sign of $z,y_a,y_b$ as necessary, we obtain
\begin{equation}\label{minus:third}
 z=(1-4bc)t+(4bc-3)c,\qquad X\le8.1B,\qquad z\equiv t+c\pmod{2c}.
\end{equation}
Let $e_0$ be the smaller in modulus of the two formal regular values.
Their product is $(c-a-b)^2-4(ab-1)$ and the larger modulus is at
least $2ABC-A-B-C$, by their sum. Thus \eqref{gap:small} gives
$|e_0|<0.046C$. The proof of Lemma~\ref{gap:short} applies without
further changes to its estimates. Indeed, $g_3(a)=0$ would again give
$2c\mid s\pm t$ with $s^2=ac-1$, hence $A>C-3/C$ and $e_0=0$.
Then $c=a+b\pm2r$, $r^2=ab-1$, and the identities
$s^2=(a\pm r)^2$, $t^2=(b\pm r)^2$ (with the same sign) give the
same contradiction. For $g_3(a)\ne0$, the proof uses only
\eqref{gap:long}, \eqref{gap:lambda}, \eqref{gap:a4} and the bounds
on $X,H$, so it still yields $|w_4(a)|<0.62C$.

Write $w=w_4(a)=t+\sigma c$. By \eqref{minus:steps} and
\eqref{minus:third}, $\sigma\equiv1\pmod2$; the norm argument at
the end of Section~\ref{sec:gap} gives $\sigma=\pm1$.
Choose signs of $r,s$ so that $e_0=a+b+c-2abc+2rst$ and put
$\beta=at-rs$. The modified identities are
\[
 \begin{gathered}
 \beta^2=1-ae_0,\qquad 2t\beta=-(a+e_0-b-c),\\
 2t(-\beta-\sigma)=a+e_0-(w^2+1)/c.
 \end{gathered}
\]
With $U=|t|/C$, the bounds $0.38<U<1.001$, $A/C\le B/C\le U^2+C^{-2}$
and $|e_0|<0.046C$ give $|\beta+\sigma|<1$ by the same estimate.
Hence $\beta=-\sigma$, $e_0=0$, $w^2=ac-1$ and $v_4(a)^2=a^2-1$.
The unit factorization gives $v_4(a)=0$, $a^2=1$, and therefore
\[
 Z=|w|\,|1-8ac+8a^2c^2|,\qquad \sqrt{C-1}\le |w|\le\sqrt{C+1}.
\]
If $\sigma=-1$, \eqref{minus:third} reads $z=(1-4bc)w-2c$.
If $\sigma=1$, it reads $z=(1-4bc)(w-2c)-2c$ and $t=w-c$.
In the first case the reverse triangle inequality gives exactly
$(8C^2-8C-1)|w|\le(1+4C^2)|w|+2C$; in the second, $B/C>0.8$
and $6C^3<Z<0.82C^3$ as in the final estimates of the proof of
Proposition~\ref{prop:gap}. Both are impossible.
\end{proof}

\begin{lemma}\label{lem:minus-upper}
Suppose $\{a,b,c,d,e\}$ is a $D(-1)$-quintuple with
$D\ge6\cdot10^{13}$ and $B\le T=(D/60)^{1/6}$. Then $E<D^{43}$.
\end{lemma}
\begin{proof}
In Section~\ref{sec:upper} replace $\mathcal N=abd$ by $\mathcal N=-abd$.
The residue argument for integrality in Lemma~\ref{lem:hp-forms}
requires only $ab\mid\mathcal N$, $a\mid\mathcal N+a$ and
$b\mid\mathcal N+b$. Its independence argument also applies,
since the six poles remain distinct and $\mathcal N\ne0,-a,-b$.
The contour bounds in Lemma~\ref{lem:hp-bounds} are unchanged because
$|\mathcal N|=ABD$ and the nodes are the same. In the proof of
Proposition~\ref{prop:upper} take
\[
 u_0=ab\sqrt{de-1},\quad
 u_a=a\sqrt{bd-1}\sqrt{be-1},\quad
 u_b=b\sqrt{ad-1}\sqrt{ae-1}.
\]
With $\theta_k=(1+k/\mathcal N)^{1/2}$ and $v=ab/k$,
$(u_k/u_0)^2=\theta_k^2(1-1/(ve))/(1-1/(de))$.
The estimate \eqref{up:approx} and the bound
$|u_0|^2\le2A^2B^2DE$ still hold, so the same argument gives
$n\le13$ and $E<D^{43}$.
\end{proof}

\begin{proposition}\label{prop:minus-large}
There is no $D(-1)$-quintuple in $\OK$ with $D\ge6\cdot10^{13}$ and
$B\le (D/60)^{1/6}$.
\end{proposition}
\begin{proof}
Put $T=(D/60)^{1/6}$. Lemmas~\ref{lem:minus-weak} and
\ref{lem:minus-upper} give the bounds \eqref{lg:sizes}, using
$C<25$ directly if necessary. We follow the proof of
Theorem~\ref{thm:first}, with the following changes.

Fix $z^2=de-1$. For $p=a,b,c$ choose $r_{pd}^2=pd-1$, $y^2=pe-1$
and $\nu^2=pd$ with $\rho=|r_{pd}+\nu|>1$. With
$\eta=d/\nu$, choose $y$ as in Section~\ref{sec:large}, and let
$U=z+\eta y$, $U'=z-\eta y$, $J=|1-d/p|$. Now $UU'=-(1-d/p)$,
and $\rho^2+\rho^{-2}=2(|pd-1|+PD)$, where $P=|p|$.
In particular $4PD-3<\rho^2\le4PD+2$. These bounds and
$2D^2<|U|<3D^{22}$ allow the same choice of $h_p\le22$ with
$\sqrt J/\rho\le |U|\rho^{-2h_p}\le\sqrt J\,\rho$.
Normalize the even powers by using
\[
 S_p=-\begin{pmatrix}r_{pd}&d\\p&r_{pd}\end{pmatrix}^{\!2}
 =\begin{pmatrix}1-2pd&-2dr_{pd}\\-2pr_{pd}&1-2pd\end{pmatrix}.
\]
Then $\det S_p=1$ and $(W_p,\widehat X_p)^{\mathsf T}
=S_p^{-h_p}(z,y)^{\mathsf T}$ satisfies
\begin{equation}\label{minus:centres}
 W_p^2=df_p-1,\quad \widehat X_p^2=pf_p-1,\quad f_p\in\OK,
 \qquad W_p\equiv z\pmod{2d}.
\end{equation}
The eigenvalue moduli are $\rho^2$ and $\rho^{-2}$ as before,
so the same reduction bounds give $|W_p|\le D+P$, $|f_p|\le D+3C$.

If $W_p\ne W_q$, write $W_p=ud+v$ and $W_q=-ud+v$; as in
Section~\ref{sec:large}, $u,v\in\OK$, $|u|=1$, $|v|^2\le3DC$.
Choose $L=\pm r_{pd}\widehat X_p-pW_p$ as in the positive-sign proof.
Here $2pW_p L+L^2=1-p(d+f_p-p)$, so the same bound gives $|L|<3$.
Substitution of $df_p=W_p^2+1$ yields
\[
 2uL+1+u^2=\frac{1-L^2}{pd}+\frac p d
 -2(u+L)\frac v d-\frac{v^2+1}{d^2}.
\]
Its right side has modulus less than one by the estimate in that
proof. Thus $L=-(u+u^{-1})/2\in\{-1,0,1\}$. Since $K\ne\Q(\sqrt{-1})$,
$L\ne0$, and so $u=\pm1$, $L=-u$. Substituting these into the
identity for $L$ gives $v^2=pd-1$; the calculation for $q$ yields
$v^2=qd-1$, a contradiction. Hence all three reduced pairs have a
common $W$ and $f$. Here $f\ne0$ since $W^2=df-1$.

For $|f|>C$, we have $f\ne d$, since otherwise
$(W-d)(W+d)=-1$ would force $D\le1$. Thus $\{a,b,c,d,f\}$ is a
quintuple, all of whose quadruples are irregular. Applying
Lemma~\ref{lem:minus-weak} as in the proof of \eqref{lg:fstar}, and
using \eqref{lg:sizes} when $|f|\le C$, gives
\begin{equation}\label{minus:fbound}
 1\le |f|\le D^{1/3}/(2A^{2/3}).
\end{equation}
The growth bounds \eqref{lg:growth} hold with $f_*=|f|$ for $p=a,b$:
the proof uses only the bounds on $\rho,|U|,J$ and
$|W\pm\eta\widehat X_p|$, for which the same absolute-value estimates hold. In particular
$2\le h_p\le22$.

Write $S_p=I-2\mathsf B$ with first row of $\mathsf B$ equal to
$(pd,dr_{pd})$. The first row of $\mathsf B^2$ is now $(-pd,0)$
modulo $d^2$ and that of $\mathsf B^3$ vanishes modulo $d^2$.
Thus the binomial expansion gives
\[
 z\equiv W-2dY_p\pmod{2d^2},\qquad
 Y_p=h_p^2pW+h_pr_{pd}\widehat X_p.
\]
The estimate following \eqref{lg:growth} gives $|Y_a-Y_b|<0.942D$;
so $d\mid Y_a-Y_b$ implies $Y_a=Y_b$. Moreover,
$|r_{pd}\widehat X_p/W|\le P+0.51$, as before, since the same
upper bound $(PD+1)(P|f|+1)/(D|f|-1)$ applies to its squared modulus.
Consequently the unequal-index comparison in Section~\ref{sec:large}
would give $D\le4\exp(7)|f|$, contradicting \eqref{minus:fbound}.
Hence $h_a=h_b=h$.

Put $V_p=r_{pd}\widehat X_p$. The final identities replacing
\eqref{lg:sumdiff} are
\[
 V_b-V_a=h(a-b)W,\qquad
 hW(V_a+V_b)=d+f-(a+b)df.
\]
Multiplying the second by $f$ and using $df=W^2+1$ gives
$W\mid f^2-(a+b)f+1$. The modulus estimate following
\eqref{lg:sumdiff} is unchanged by the sign, so this quotient has
modulus less than $0.36$. Thus $f^2-(a+b)f+1=0$ and $f$ is a unit.
Substitution gives $h(V_a+V_b)=-fW$ and $W\mid2hV_p$ for $p=a,b$.
Squaring and reducing modulo $W^2$ yields
\[
 W^2\mid4h^2(pf-1)(p/f-1).
\]
The right side has modulus at most $4\cdot22^2(1+T)^2<D-1\le|W|^2$,
so it vanishes. Hence $\{a,b\}=\{f,f^{-1}\}$. Taking $p=f$ in
\eqref{minus:centres} gives $x^2=f^2-1$. The factors $f\pm x$
are units, and the parallelogram identity gives $x=0$ and $f^2=1$.
Thus $a=b$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:minus-range}
Any $D(-1)$-quintuple in a non-Gaussian imaginary quadratic integer
ring must satisfy
\begin{equation}\label{minus:range}
 B<100,\qquad C<18821,\qquad D<6\cdot10^{13}.
\end{equation}
\end{corollary}
\begin{proof}
If $B\ge100$, Lemma~\ref{lem:minus-strong} gives $D\ge60B^6$,
so Proposition~\ref{prop:minus-large} applies. If $B<100$ and
$D\ge6\cdot10^{13}$, that proposition again applies. Finally
$C\ge18821$ would give $D>9C^3>6\cdot10^{13}$ by
Lemma~\ref{lem:minus-weak}.
\end{proof}

\subsection{The remaining finite range}\label{sec:minus-finite}

\begin{proposition}\label{prop:minus-finite}
If $K\ne\Q(\sqrt{-1})$, there is no $D(-1)$-quadruple in $\OK$ with
\[
 B<100,\qquad C<18821,\qquad D<6\cdot10^{13}.
\]
\end{proposition}
\begin{proof}
Put $C_0=18821$, $D_0=6\cdot10^{13}$. For a fixed pair $a,b$ with
$1\le A\le B<100$ and $r^2=ab-1$, suppose first that $r\ne0$.
Choose $\nu^2=ab$ so that $\rho=|r+\nu|>1$. Indeed, if both
$|r+\nu|$ and $|r-\nu|$ were one, their product being $-1$ would
force $r$ to be purely imaginary with $|r|\le1$. This is impossible
for a nonzero algebraic integer in a non-Gaussian field.
For a common extension, let $x^2=ag-1$, $y^2=bg-1$.
The matrix $\bigl(\begin{smallmatrix}r&a\\b&r\end{smallmatrix}\bigr)$
has determinant $-1$ and sends the sign of the square conditions to
its negative at each step. The two eigen-coordinates have product of
modulus $J=|1-a/b|\le2$. As in Lemma~\ref{lem:reduce}, an unrestricted
integer power gives a seed satisfying
\[
 \begin{gathered}
 x_0^2=ag_0+\delta_0,\quad y_0^2=bg_0+\delta_0,\qquad
 \delta_0\in\{1,-1\},\\
 |x_0|^2\le\frac J4(\rho+\rho^{-1}+2)\le1+\sqrt{AB+1}<102.
 \end{gathered}
\]
Here $(\rho+\rho^{-1})^2=2(|ab-1|+AB)+2\le4AB+4$.
It suffices to enumerate these seeds for both signs, retaining integral
$g_0=(x_0^2-\delta_0)/a$ and square $bg_0+\delta_0$. The norm bound
also gives $|g_0|\le103$.

For either choice of direction, the exact recurrence is
\begin{align*}
 \delta_j&=(-1)^j\delta_0,\\
 g_1&=(2ab-1)g_0+\delta_0(a+b)\pm2rx_0y_0,\\
 g_{j+2}&=(4ab-2)g_{j+1}-g_j+2\delta_{j+1}(a+b).
\end{align*}
All these formulas follow from the matrix and its inverse. Retain only
indices with $\delta_j=-1$. The enumeration in each direction may stop
when $|g_j|\ge D_0$: since $|4ab-2|=|4r^2+2|\ge\sqrt{12}>3$,
the moduli thereafter increase strictly by the reverse triangle
inequality. For nonunit $r$ this multiplier bound follows from
$|r|^2\ge2$; for a unit it follows from the unit groups of non-Gaussian
imaginary quadratic rings. At the first crossing of $D_0$ the previous
modulus is smaller, and $2(A+B)<400$, so the induction applies.

Only finitely many fields must be considered. We have
$|a|^2,|b|^2,|r|^2\le10000$. For $\kappa>40000$, all three are rational
integers by Lemma~\ref{lem:integral-basis}. Simultaneous negation makes
$a,b$ positive. The reduced $x_0$ is then real by its norm bound.
If $\delta_0=-1$, the equation for $y_0^2$ is nonnegative. If
$\delta_0=1$, the only possible negative value occurs for $x_0=0$,
when $a=1$ and $|y_0|^2<100$, also forcing $y_0$ to be real in these
fields. Thus all generated coordinates are rational integers and every
retained $D(-1)$-extension is positive. Theorem~\ref{thm:classical-minus}
excludes a quadruple. In fact the same argument omits rational pairs
when $\kappa>408$.

If $r=0$, then $ab=1$ and $a,b$ are distinct inverse units. This is
possible in a non-Gaussian ring only for the Eisenstein field.
The common extensions satisfy
\[
 (ay-x)(ay+x)=1-a^2\ne0,
 \qquad x^2=ag-1,\quad y^2=bg-1.
\]
Enumerate the finitely many ordered factorizations of $1-a^2$ in
$\OK$, recover $x,y$ by their difference and sum and keep precisely
the integral solutions of the original equations.

For each squarefree $1<\kappa\le40000$, the pairs are enumerated by
$r^2=ab-1$ as in Proposition~\ref{prop:finite}, but with
$b=(r^2+1)/a$. From the preceding recurrence or the unit-factorization
case, retain distinct extensions with $B\le|g|<D_0$, different from
$a,b$. Check every unordered pair $c,d$ of these extensions with
$C\le D$ and $C<C_0$ for the square condition $cd-1\in\OK^2$.
The enumeration uses the exact square test in Section~\ref{sec:finite}.
We perform it in two ways: by the second-order recurrence for $g_j$
above, and by direct iteration of the two square-root coordinates.
The pair and seed enumerations are common to both implementations.
Their totals agree, including the inverse-unit pairs in the
Eisenstein field. The results, counted with multiplicity across
initial pairs, are as follows.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\
\midrule
Squarefree radicands $1<\kappa\le40000$ & $24\,309$\\
Initial pairs with $r\ne0$ & $110\,188$\\
Inverse-unit pairs with $r=0$ & $2$\\
Pell seeds (both signs) & $137\,925$\\
Distinct extensions within each pair & $410\,606$\\
Final tests for $cd-1$ & $415\,711$\\
Quadruples found & $0$\\
\bottomrule
\end{tabular}
\end{center}
The program uses C++17 with 128-bit integer arithmetic. Integer square
roots are corrected exactly and the candidate roots are squared to
verify the original equations. In a reproducibility run with four
OpenMP threads on an Intel Xeon Platinum 8573C processor, the two
enumerations took $0.747$ and $0.767$ seconds of wall-clock time,
respectively, excluding initialization and compilation. Both searches
returned an empty list of quadruples.
\end{proof}

\begin{theorem}\label{thm:minus}
There is no $D(-1)$-quintuple in the ring of integers of an imaginary
quadratic field.
\end{theorem}
\begin{proof}
For $K=\Q(\sqrt{-1})$ this follows from Lemma~\ref{lem:minus-regular} and
Theorem~\ref{thm:plus}. Suppose $K\ne\Q(\sqrt{-1})$ and that a
$D(-1)$-quintuple exists. By Corollary~\ref{cor:minus-range}, its first
four entries satisfy \eqref{minus:range}, contrary to
Proposition~\ref{prop:minus-finite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Any $D(\varepsilon)$-tuple of at least five elements contains a
$D(\varepsilon)$-quintuple. The cases $\varepsilon=1$ and
$\varepsilon=-1$ are excluded by Theorems~\ref{thm:plus}
and~\ref{thm:minus}, respectively.
\end{proof}

\section*{Computational remarks}

The finite enumerations in Section~\ref{sec:finite} were reproduced
using exact integer arithmetic, with the totals recorded in
Propositions~\ref{prop:top} and~\ref{prop:finite}. For the negative sign,
the two recurrence forms in Proposition~\ref{prop:minus-finite} gave
identical counts and an empty list of quadruples, so no additional
fifth-extension computation is needed. The proofs of exhaustiveness
are the orbit reductions and search bounds in the respective
propositions; the numerical totals alone do not establish exhaustiveness.

\section*{Acknowledgements}

The research problems and overall proof strategy were formulated by the
author. ChatGPT (OpenAI) was used to assist in developing and refining
mathematical arguments, implementing computational procedures, and
preparing the manuscript. DeepSeek was also used to check earlier versions
of the proofs. The author takes full responsibility for the mathematical
content of the paper.


\end{document}